\documentclass[11pt,a4paper]{article}
\makeatletter
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[top=25.5mm,bottom=25mm,left=30mm,right=27mm,headheight=24pt,headsep=20pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{newpxtext,newpxmath}
\newcommand*{\SourceSansPro@scale}{0.94}

\usepackage{microtype}
\usepackage{tikz,fancyhdr,needspace,booktabs,array}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{colorlinks=true,urlcolor=jade,linkcolor=jade,citecolor=jade,
  hypertexnames=false,pdfauthor={Sinity},pdfdisplaydoctitle=true}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\definecolor{ink}{HTML}{152B38}
\definecolor{bodyink}{HTML}{17232B}
\definecolor{jade}{HTML}{006F68}
\definecolor{clay}{HTML}{994925}
\definecolor{plum}{HTML}{6A4C93}
\definecolor{muted}{HTML}{4B626B}
\definecolor{thinrule}{HTML}{B9CDCC}
\definecolor{sea}{HTML}{D9EFEB}
\definecolor{paper}{HTML}{F0F5F5}
\definecolor{warm}{HTML}{F9E5D8}
\definecolor{amber}{HTML}{FFF4DC}
\colorlet{lacquer}{clay}\colorlet{wash}{paper}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\belowdisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{7pt plus 1.5pt minus 1.5pt}%
  \color{bodyink}}
\newcommand{\smallcapline}[1]{{\sffamily\bfseries\fontsize{8.4}{10}\selectfont\textls[120]{#1}}}
\newcommand{\orient}[1]{\textcolor{jade}{\smallcapline{#1}}}
\newcommand{\hairline}{\par\nointerlineskip{\color{thinrule}\hrule height .45pt}\nointerlineskip}
\newcommand{\masthead}[1]{{\color{muted}\sffamily\fontsize{9.2}{11}\selectfont #1}}
\newcommand{\slashsep}{\hspace{1.2em}\textcolor{thinrule}{/}\hspace{1.2em}}
\newcommand{\bd}[1]{\textbf{\color{ink}#1}}
\newcommand{\lead}[1]{\par\noindent\bd{#1}\enspace}
\newcommand{\word}[1]{\textnormal{\texttt{#1}}}
\newcommand{\lean}[1]{\leavevmode{\ttfamily\small\detokenize{#1}}}
\newcommand{\flushend}[1]{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil\hbox{#1}%
  {\parfillskip=0pt\finalhyphendemerits=0\par}}
\newcommand{\pmark}{\flushend{\textcolor{jade}{$\blacksquare$}}}

\newcommand{\@field}{}\newcommand{\field}[1]{\renewcommand{\@field}{#1}}
\newcommand{\@short}{}\newcommand{\shorttitle}[1]{\renewcommand{\@short}{#1}}
\newcommand{\@version}{}\newcommand{\version}[1]{\renewcommand{\@version}{#1}}
\newcommand{\@pdate}{}\newcommand{\paperdate}[1]{\renewcommand{\@pdate}{#1}}
\newcommand{\@flinks}{}\newcommand{\footlinks}[1]{\renewcommand{\@flinks}{#1}}
\newcommand{\papertitle}[3][30]{\thispagestyle{opening}\pdfbookmark[0]{\@short}{title}%
  {\fontsize{#1}{\fpeval{1.14*#1}}\selectfont\bfseries\color{ink}#2\par}\vspace{8pt}%
  {\sffamily\color{ink}\large\bfseries Sinity\par}%
  {\sffamily\small\color{muted}#3\par}\vspace{9pt}}
\AtEndDocument{\label{lastpage}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{thinrule}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{opening}{%
  \fancyhead[L]{\color{jade}\smallcapline{\@field}}%
  \fancyhead[R]{\masthead{\ifx\@version\@empty\else\@version\slashsep\fi\@pdate}}%
  \fancyfoot[L]{\masthead{\@flinks}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-10pt plus -3pt minus -2pt}{2.6pt}%
  {\color{jade}\sffamily\bfseries\fontsize{12.6}{15.5}\selectfont}}
\newcommand{\parttitle}[2]{\Needspace{7\baselineskip}\par\addvspace{16pt}%
  \phantomsection\def\@currentlabel{#1}\label{sec:#1}\pdfbookmark[1]{#1\space\space#2}{sec:#1}%
  {\color{ink}\fontsize{18}{22}\selectfont\bfseries
  \noindent\llap{\textcolor{jade}{\fontsize{15}{18}\selectfont #1}\hspace{11pt}}#2\par}%
  \nobreak\vspace{1.5pt}\@afterheading}
\let\stitle\parttitle
\newcommand{\thmbox}[2]{\par\vspace{10pt}\hairline\vspace{7pt}\orient{#1}\par\nobreak{#2\par}\vspace{7pt}\hairline\vspace{7pt}}
\newcommand{\@leansmall}[1]{{\ttfamily\detokenize{#1}}}
\newcommand{\@endtag}{}
\newcommand{\stmt}[2][jade]{\par\if@nobreak\vspace{2pt}\nobreak\else\Needspace{3\baselineskip}\addvspace{7pt}\fi\gdef\@endtag{}%
  \noindent\textcolor{#1}{\smallcapline{#2}}\quad\ignorespaces}
\newcommand{\thm}[2]{\stmt{THEOREM #1}\gdef\@endtag{\@leansmall{#2}}}
\newcommand{\lem}[2]{\stmt{LEMMA #1}\gdef\@endtag{\@leansmall{#2}}}

\newcommand{\wthm}[1]{\stmt[clay]{THEOREM #1}\gdef\@endtag{\textcolor{clay}{\sffamily written proof, not formalized}}}
\newsavebox{\@tagbox}
\newcommand{\upr}{\ifx\@endtag\@empty\par\else
  \sbox{\@tagbox}{\footnotesize\color{muted}[\@endtag]}%
  \ifdim\wd\@tagbox>\linewidth\par{\raggedleft\footnotesize\color{muted}[\@endtag]\par}%
  \else\flushend{\usebox{\@tagbox}}\fi\fi\gdef\@endtag{}\addvspace{3pt}}
\newcommand{\leanend}[1]{\flushend{\footnotesize\color{muted}[\@leansmall{#1}]}}
\newcommand{\pf}{\par\noindent\textit{Proof.}\ \ignorespaces}

\renewcommand{\tagform@}[1]{\maketag@@@{\color{jade}\sffamily\small(\ignorespaces#1\unskip\@@italiccorr)}}

\newcommand{\fig}[3]{\par\addvspace{9pt}\noindent\begin{minipage}{\linewidth}{\centering #2\par}\vspace{7pt}%
  {\small\bd{Figure #1.}\enspace #3\par}\end{minipage}\par\addvspace{9pt}}
\newcommand{\tabcap}[2]{\par\nobreak\vspace{2pt}{\small\bd{Table #1.}\enspace #2\par}\vspace{5pt}}

\newcommand{\entry}[2]{\par\noindent\hangindent=1.7em\hangafter=1%
  \makebox[1.7em][l]{\textcolor{jade}{\sffamily\bfseries #1}}#2\par}
\newlength{\bibwidth}
\newcommand{\references}{\par\addvspace{14pt}\Needspace{6\baselineskip}\hairline\vspace{7pt}%
  \phantomsection\pdfbookmark[1]{References}{refs}\orient{REFERENCES}\par\nobreak}
\newcommand{\bibentry}[2]{{\small\emergencystretch=3em\par\noindent\hangindent=\bibwidth\hangafter=1%
  \hypertarget{bib:#1}{\makebox[\bibwidth][l]{\textcolor{jade}{\sffamily\bfseries #1}}}#2\par}}
\renewcommand{\cite}[2][]{\textcolor{jade}{[\def\@sep{}\@for\@k:=#2\do{\@sep\def\@sep{,\,}%
  \hyperlink{bib:\@k}{\@k}}%
  \if\relax\detokenize{#1}\relax\else, #1\fi]}}
\newcommand{\provenance}[1]{\par\addvspace{12pt}\Needspace{4\baselineskip}\hairline\vspace{7pt}{\sffamily\small\color{muted}\bd{Provenance.} #1\par}}

\newcommand{\offer}[2]{\begin{tikzpicture}[x=9mm,y=1mm,baseline=0]
  \foreach \l/\k [count=\i] in {#2} {\global\let\offern\i}
  \coordinate (r) at ({(\offern+1)/2},15);
  \foreach \l/\k [count=\i] in {#2} {\if x\k
      \draw[clay,line width=.7pt,densely dashed] (r)--(\i,3.2);\draw[clay,line width=.7pt,fill=white] (\i,0) circle[radius=2.5mm];
      \node[inner sep=0pt,text=clay] at (\i,0) {\small\word{\l}};
    \else\draw[jade,line width=.8pt] (r)--(\i,3.2);\fill[jade] (\i,0) circle[radius=2.6mm];
      \node[inner sep=0pt,text=white] at (\i,0) {\small\word{\l}};\fi}
  \fill[ink] (r) circle[radius=.8mm];\node[anchor=south,inner sep=5pt] at (r) {\word{#1}};
\end{tikzpicture}}
\makeatother
\hypersetup{pdftitle={Independent transversals under a union condition},pdfsubject={Lower bounds for the number of independent transversals when two conflicting labels together block at most one row's worth of labels},pdfkeywords={independent transversals, permanents, van der Waerden conjecture, triangle density, entropy, counting, Lean}}
\field{GRAPH THEORY}\version{Version 12}\paperdate{24 December 2026}
\shorttitle{Independent transversals under a union condition}
\footlinks{\hyperref[sec:1]{Results and status}\slashsep\hyperref[sec:9]{What is open}}
\newcommand{\PP}{\mathbf P}
\newcommand{\SL}{\textcolor{jade}{\sffamily\bfseries Lean}}
\newcommand{\SW}{\textcolor{clay}{\sffamily\bfseries Written}}
\newcommand{\SC}{\textcolor{lacquer}{\sffamily\bfseries Computer}}
\usetikzlibrary{patterns}

\begin{document}
\papertitle[25]{Independent transversals\\under a union condition}{Directed by Sinity. Proofs, computations and text by AI systems. No human mathematical review.}
{\small
\lead{Abstract.}
Take $n$ rows of $r$ labels, with conflicts between some labels of different rows, and choose one label from every row without a conflict. Haxell's theorem gives such a choice if every label has at most $r/2$ conflicts. We assume less: any two
labels in conflict together block at most $r$ labels. We conjecture that there are then at least $r^n\,n!/n^n$ choices. This contains van der Waerden's bound for permanents. We prove it for at most five rows and determine the cases of equality. For every $n$ we prove the analogous sharp bounds for the average over all sets of three and of four rows. These proofs are verified in Lean. Sharper steps from two to three rows ($n\ge3$) and from three to four ($n\ge6$) have written proofs. So has the bound for disjoint cliques of any smaller weight, which is a case of a more general conjecture. Four and five rows follow from one inequality for all conflict graphs, whose analogue fails for ten or more rows, and from $13$ rows on with any constant. For all $n$ we prove at least $(c'r)^n$ choices if no label has more than $(1-c)r$ conflicts, where $c'>0$ is explicit and depends only on $c$. We also find a random choice that is uniform in every row, and prove an entropy form of the conjecture for two rows and for any number of equal rows. These three results are verified in Lean too. So is the sharp bound for the mean number of rows without a conflict.\par}

\stitle{1}{The conjecture}

There are $n$ groups of $r$ pupils. We want one pupil from each group, no two from the same school class. If every class has at most $r$ pupils in the $n$ groups together, this is always possible, and there are at least $r^n\,n!/n^n$ ways to do it. This is a form of van der Waerden's bound
for permanents (Section~2).

Now let the conflicts be arbitrary. We call the groups \emph{rows} and their members \emph{labels}, and assume $r\ge1$ throughout. Conflicts are pairs of labels from different rows, and $N(x)$ is the set of labels in conflict with $x$. An \emph{independent transversal} consists of one label from every row, no two in conflict. In the example, $N(x)\cup N(y)$
is the whole class of $x$ and $y$ whenever these are in conflict.

\lead{Union condition.} \emph{$|N(x)\cup N(y)|\le r$ for every two labels $x,y$ in conflict.}

\fig{1}{\begin{tikzpicture}[x=1cm,y=1cm]
\newcommand{\pupil}[4]{\node[circle,fill=#3,draw=#4,line width=1.1pt,text=white,inner sep=0pt,minimum size=6mm,font=\sffamily\bfseries\small] at (#1,#2) {};}
\foreach \i in {1,2,3} \node[left,font=\sffamily\footnotesize,text=muted] at (-.5,1-\i) {row \i};
\foreach \y in {0,-1,-2} {\pupil{0}{\y}{jade}{white}\pupil{.9}{\y}{clay}{white}\pupil{1.8}{\y}{plum}{white}}
\draw[ink,line width=1.2pt] (.9,0) circle[radius=.4] (0,-1) circle[radius=.4] (1.8,-2) circle[radius=.4];
\begin{scope}[xshift=5cm]
\foreach \y in {0,-1,-2} \draw[thinrule,fill=paper] (0,\y-.2) rectangle (6,\y+.2);
\fill[jade!55] (2.6,-1.2) rectangle (4.0,-.8) (1,-2.2) rectangle (3,-1.8);
\fill[clay!50] (.8,-.2) rectangle (2.2,.2);
\fill[clay!50] (3,-2.2) rectangle (4,-1.8);
\fill[pattern=north east lines,pattern color=clay] (2,-2.2) rectangle (3,-1.8);
\draw[ink,line width=.9pt] (1.5,0)--(3.3,-1);
\fill[ink] (1.5,0) circle[radius=.09] (3.3,-1) circle[radius=.09];
\node[above,font=\small] at (1.5,.17) {$x$};\node[above right,font=\small] at (3.3,-.87) {$y$};
\node[right,font=\footnotesize,text=clay] at (2.25,0) {$N(y)$};
\node[right,font=\footnotesize,text=jade] at (4.05,-1) {$N(x)$};
\end{scope}
\end{tikzpicture}}{Left: three rows with one pupil from each of three classes. Six of the $27$ choices avoid a repeated class. Right: the union condition. Two labels $x,y$ in conflict together block at most as many labels as one row contains. Common ones count once.}

\thmbox{CONJECTURE 1.1}{Under the union condition there are at least $r^n\,\dfrac{n!}{n^n}$ independent transversals.}

\pagebreak
\thmbox{THEOREM 1.2}{The conjecture holds for $n=3,4,5$: under the union condition there are at least $\frac29r^3$, $\frac3{32}r^4$ and $\frac{24}{625}r^5$ independent transversals. Equality holds if and only if the labels fall into $n$ classes, each with $r/n$ labels in every row, and two labels of different rows conflict exactly if they are in the same class.\flushend{\footnotesize\color{muted}[\textcolor{clay}{\sffamily Lean}]}}

Such classes give equality for every $n$: they satisfy the union condition, and an independent transversal takes its labels from $n$ different classes, which leaves $n!\,(r/n)^n$ choices (\lean{classes_count}). The work is in the bound and in the other direction.

It is often convenient to give weights to the labels. Let every row be a finite set with positive weights of sum~$1$, and write $m(A)$ for the total weight of a set $A$ of labels, over all rows. The union condition becomes $m(N(x)\cup N(y))\le1$ for all $x,y$ in conflict. Choose one label from each row at random with these
probabilities, independently. The conjecture then says that there is no conflict with probability at least $n!/n^n$. Equal weights $1/r$ give the first form. Conversely, the first form implies the second: for rational weights replace each label by several copies, and note that rational weights are dense among those allowed for a given graph.

\subsection*{1.1\quad How strong is the condition?}

If every label has at most $r/2$ conflicts, the union condition holds. It also holds if $|N(x)|+|N(y)|\le r$ for all conflicts. By itself it allows labels with up to $r-1$ conflicts, but no more: if $x$ and $y$ are in conflict, then $x$ lies in $N(y)$ and not in $N(x)$, so $|N(x)|\le r-1$.

For at most $r/2$ conflicts per label, Buys, Kang and Ozeki conjectured $2(r/2)^n$ independent transversals (\cite{BKO}; in this form \cite[Conjecture~4]{CHKW}). Conjecture~1.1 does not imply this, since $n!/n^n<2^{1-n}$ for $n\ge3$. It has the weaker conclusion under the weaker hypothesis: a factor of about $r/e$ for each row in place of $r/2$. Its conjectured
extreme case is a permanent, and for permanents strong tools exist. This is one reason to study it. For rows of $r=2d$ labels with at most $d$ conflicts at each label, the sharp bound $2d^n$ is proved for $n\le7$: in \cite{CHKW} for $n\le3$, in notes by BeiningWu \cite{BW} for $n=4,5$, and with a computer in \cite[Theorem~9.1]{AD} for $4\le n\le7$. There Theorem~1.2 gives less, for example $\frac32d^4$ for four rows.

One case of the conjecture is easy. If every label has at most $r/n$ conflicts \emph{in each other row}, choose the labels row by row. After $i$ choices at least $r-ir/n$ labels of the next row are free, and the product of these numbers is $r^nn!/n^n$. The difficulty is the uneven case, as in van der Waerden's theorem.

\subsection*{1.2\quad Results and their status}

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright}p{0.71\linewidth}>{\raggedright}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.12\linewidth}@{}}
\toprule
\textsf{\textbf{Statement (under the union condition)}} & \textsf{\textbf{Where}} & \textsf{\textbf{Status}}\\
\midrule
at least $r^n\,n!/n^n$ independent transversals & Conj.~1.1 & open\\
the same for $n=2$, with the case of equality & Section~2 & \SL\\
the same for $n=3,4,5$, with the case of equality & Thm.~1.2 & \SL\\
the same if all conflicts lie inside pieces of at most $r$ labels; a corollary of Gurvits's theorem & Thm.~2.1 & \SL\\
$\prod_{j<n}(1-jD/n)$ if all conflicts lie inside pieces of weight at most $D$, for every $D\le1$ & Thm.~2.2 & \SW\\
the analogous bound for sets of three and of four rows out of $n$, for every $n$, with the case of equality & Thm.~3.5 & \SL\\
stronger: a sharp step from $k-1$ to $k$ rows, for $k=3$ and for $k=4$, $n\ge6$ & Thm.~3.6 & \SW\\
a stronger inequality for $n=4,5$, for all conflict graphs & Thm.~3.2 & \SL\\
the analogue of this inequality is false for $n\ge10$, and for $n\ge13$ with any factor $\kappa\ge0$ & Prop.~3.4 & \SL\\
at least $(c'r)^n$, with $c'$ depending on $c$, if every label has at most $(1-c)r$ conflicts, and also if about $n/\log n$ rows are exempt from this & Thm.~5.2 & \SL\\
at least $0.98\,\bigl(r/(12n(1+\log n))\bigr)^n$, no further condition & Thm.~5.3 & \SL\\
at least $(c'r)^n$ if at most about $nr/\log n$ labels, in any rows, have more than $(1-c)r$ conflicts & Thm.~5.5 & \SL\\
$(c'(\varepsilon)\,r)^{(1-\varepsilon)n}$ partial transversals that miss at most $\varepsilon n$ rows & Thm.~5.4 & \SL\\
the cheapest independent transversal for random costs, if all conflicts lie inside pieces of at most $r$ labels & Thm.~5.6 & \SW\\
a random independent transversal that is uniform in every row & Thm.~6.1 & \SL\\
rows of different sizes, under (6.1): half of the uniform probabilities; all of them if labels outside the largest rows have at most one conflict & 6.2, 6.3 & \SL\\
an entropy form (Question~9.5) for equal rows and for $n=2$ & 7.1, 7.2 & \SL\\
the bound $n!/n^n$ for random vertices of a graph with claw-free components, with one distribution inside each component & Thm.~7.3 & \SL\\
the sharp bound for the mean number of rows without a conflict & Thm.~8.2 & \SL\\
the same for sets of $k$ rows, for $n$ classes of weight~$1$ (known) & Thm.~8.1 & \SL\\
the inequality (2.1), a possible step to the conjecture, is false & Section~2 & \SC\\
at least $(c'r)^n$ with an absolute constant $c'$, no further condition & Section~9 & open\\
\bottomrule
\end{tabular}
\end{center}
\tabcap{1}{The results. \SL: there is a proof in Lean (Appendix~A). \SW: written proof, not in Lean; for three rows it uses a certificate that a program checks. \SC: the last step is a computation with a program, not in Lean.}

\stitle{2}{First cases and evidence}

\lead{Two rows.} Here the bound is $\frac12$. Let $f(x)=m(N(x))$, and let $e$ be the probability of a conflict. For $x,y$ in conflict, $N(x)$ and $N(y)$ lie in different rows, so $f(x)+f(y)\le1$. The average of $f(x)+f(y)$ over the conflicts, weighted by probability, is $\frac1e\sum_xm(\{x\})f(x)^2$, summed over both rows. So this sum is at most~$e$. As $\sum_xm(\{x\})f(x)=2e$ and $\sum_xm(\{x\})=2$, we get
\[
\sum_xm(\{x\})\bigl(f(x)-\tfrac12\bigr)^2\le\tfrac12-e .
\]
Hence the probability $1-e$ of no conflict is at least $\frac12$, and it is $\frac12$ exactly if every label has conflicts of weight~$\frac12$. There need not be two classes then: take a cycle of eight labels of weight $\frac14$, alternately in the two rows. The bound and the case of equality are in Lean too, for weights and for counts, and so is the example (\lean{octagon}).

\thm{2.1}{factorial_div_pow_le_sum_no_conflict} Let the labels be divided into pieces of weight at most~$1$, each spread over the rows in any way, such that conflicts occur only inside pieces. Then the probability of no conflict is at least $n!/n^n$.\upr

\pf Adding conflicts lowers the probability, so let any two labels of the same piece in different rows be in conflict. Let there be $k$ pieces, and let $a_{ij}$ be the weight of piece $j$ in row $i$. The row sums are $1$, and the column sums are at most $1$. Let $L_j(x)=\sum_ia_{ij}x_i$ and $Q=e_n(L_1,\dots,L_k)$, where $e_n$ is the elementary symmetric polynomial of degree~$n$. The probability $p$ of no conflict is the sum of $\prod_ia_{i,j_i}$ over all choices of $n$ different pieces $j_1,\dots,j_n$. So $p$ is the coefficient of $x_1\cdots x_n$ in~$Q$.

\emph{Capacity.} We show $Q(x)\ge x_1\cdots x_n$ for all $x>0$. Fix $x$ and regard $Q$ as a function of the matrix $(a_{ij})$, on the polytope of all nonnegative matrices with row sums $1$ and column sums at most~$1$. The function $e_n^{1/n}$ is concave for nonnegative arguments \cite[Theorem~2]{MaL}, and the $L_j$ are linear in the matrix. So $Q^{1/n}$ is concave and is smallest at a vertex of the polytope. The vertices are the matrices of zeros and ones in which the ones lie in different columns. There the $L_j$ are $x_1,\dots,x_n$ and zeros, and $Q=x_1\cdots x_n$.

\emph{Stability.} The polynomial $\prod_j(t+L_j(x))$ has no zero at which all variables have positive imaginary part. Such a polynomial is called stable, and its coefficients with respect to $t$ are again stable or zero. One of them is~$Q$. Gurvits \cite[Corollary~2.5]{GuS} proved that in a stable homogeneous polynomial of degree $n$ in $x_1,\dots,x_n$, with nonnegative coefficients and with $Q(x)\ge x_1\cdots x_n$ for all $x>0$, the coefficient of $x_1\cdots x_n$ is at least $n!/n^n$.\pmark

If there are exactly $n$ pieces, the matrix $(a_{ij})$ is doubly stochastic and $p$ is its permanent. The theorem is then van der Waerden's conjecture, proved by Egorychev and Falikman (see \cite{GuS}). So Conjecture~1.1 contains it.

\lead{Smaller pieces.} If the pieces have weight at most $D<1$, the bound improves, for every real~$D$.

\stmt[clay]{THEOREM 2.2} \emph{Let $0<D\le1$, and let the labels be divided into pieces of weight at most~$D$, such that conflicts occur only inside pieces. Then the probability of no conflict is at least $\prod_{j=1}^{n-1}\bigl(1-\frac{jD}n\bigr)$. If $n/D$ is an integer, $n/D$ cliques with weight $\frac Dn$ in every row give equality.}\flushend{\footnotesize\color{muted}[\textcolor{clay}{\sffamily written proof, not formalized}]}

\pf Let $a_{ij}$, $L_j$ and $Q$ be as before; now the column sums are at most~$D$. Put $N=n/D$, $K=\lfloor N\rfloor$ and $f=N-K$, so that $K\ge n$ and $0\le f<1$. We show
\begin{equation}\tag{$*$}
Q(x)\ \ge\ D^n\binom Nn\,x_1\cdots x_n\qquad(x>0),\qquad\text{where }\binom Nn=\frac{N(N-1)\cdots(N-n+1)}{n!} .
\end{equation}
Since $Q$ is stable, Gurvits's theorem then bounds the coefficient by $\frac{n!}{n^n}D^n\binom Nn=\prod_{j<n}\bigl(1-\frac jN\bigr)$, as claimed.

\emph{The worst matrix.} Let $x_1\ge\dots\ge x_n$ and $x_1\cdots x_n=1$. Let $h$ be the step function on $(0,N]$ with the value $x_i$ on the $i$-th interval of length $\frac1D$. Let $y_j=\int_{j-1}^jh$ for $j\le K$ and, if $f>0$, $y_{K+1}=\int_K^Nh$. A sum of $m$ of the numbers $L_j(x)/D$ has the form $\sum_i\theta_ix_i$ with $0\le\theta_i\le\frac1D$ and $\sum\theta_i\le m$. So it is at most $y_1+\dots+y_m$ for $m\le K$, and the sum of all is $\frac1D\sum x_i=\sum_jy_j$. In other words, $(L_j(x)/D)_j$ is majorized by $y$. The function $e_n$ is Schur-concave for nonnegative arguments: in two of them, $s$ and $t$, it has the form $Ast+B(s+t)+C$ with $A,B,C\ge0$, and $st$ grows if $s$ and $t$ move towards each other with $s+t$ fixed. So $Q(x)\ge D^ne_n(y)$. It remains to show $e_n(y)\ge\binom Nn$.

\emph{Two means.} Let $u$ be the mean of $\log y_j$ over $j\le K$. By the inequality of the means $e_m(y_1,\dots,y_K)\ge\binom Kme^{mu}$. If $f=0$, then $Ku\ge\int_0^N\log h=\frac1D\sum\log x_i=0$ by Jensen's inequality, and we are done. Let $f>0$ and $y_{K+1}=fe^v$. Then $Ku+fv\ge0$ in the same way, and with $\beta=\frac Kf-n+1>0$
\[
e_n(y)=e_n(y_1,\dots,y_K)+y_{K+1}\,e_{n-1}(y_1,\dots,y_K)\ \ge\ \binom Kne^{nu}+f\binom K{n-1}e^{-\beta u}.
\]
Put $a=K-n+1\ge1$, $g=1-f$ and $y^*=K-(n-1)f=a+g(K-a)$. By the inequality of the means with the weights $\frac{y^*}N$ and $\frac{nf}N$, which removes~$u$, the right side is at least
\[
\frac Nn\binom K{n-1}\Bigl(\frac a{y^*}\Bigr)^{y^*/N}.
\]
And $\binom Nn=\frac Nn\binom{N-1}{n-1}=\frac Nn\binom K{n-1}\prod_{b=a+1}^K\bigl(1-\frac gb\bigr)$, since $N-1=K-g$. So we have to show
\begin{equation}\tag{${*}{*}$}
\Phi(K)=(K+1-g)\sum_{b=a+1}^K\ell_b-y^*\log\frac{y^*}a\ \ge\ 0,\qquad \ell_b=-\log\Bigl(1-\frac gb\Bigr).
\end{equation}

\emph{Induction on $K$, with $a$ and $g$ fixed.} We have $\Phi(a)=0$. For $K>a$ let $w(z)=-(z-g)\log(1-\frac gz)$. When $K$ grows from $K-1$, $y^*$ grows by~$g$, and one computes
\[
\Phi(K)-\Phi(K-1)=\Bigl[\,\sum_{b=a+1}^K\ell_b-g\log\frac{y^*}a\Bigr]+w(K)-w(y^*).
\]
Since $w'(z)=-\log(1-\frac gz)-\frac gz\ge0$ and $y^*\le K$, the last difference is not negative. For the bracket let $z_j=a+gj$, so that $z_{K-a}=y^*$. It is the sum over $b=a+j$, $1\le j\le K-a$, of $\ell_b-g\log\frac{z_j}{z_j-g}$. By Bernoulli's inequality
\[
\Bigl(1+\frac g{z_j-g}\Bigr)^g\ \le\ 1+\frac{g^2}{z_j-g}\ \le\ 1+\frac g{b-g}=e^{\ell_b},
\]
where the second step says $g(a+j-g)\le a+gj-g$, that is, $g(a-g)\le a-g$.\pmark

For $D=1$ this is a second proof of the capacity step in Theorem~2.1. For disjoint cliques Theorem~2.2 answers Question~9.6 in the positive. (A label without conflicts may be divided into several labels of weight at most~$D$.) If $n/D$ is not an integer, we do not know the best bound.

\emph{What is missing for other conflicts.} Let $Q(x)$ be the sum of $\prod_{v\in S}m(v)x_{i(v)}$ over all sets $S$ of $n$ labels without conflicts, where $i(v)$ is the row of $v$; several labels of $S$ may lie in one row. The coefficient of $x_1\cdots x_n$ is again the probability of no conflict. Under the union condition a label together with its conflicts has weight at most~$1$, so Theorem~7.1 below gives $Q(x)\ge x_1\cdots x_n$ in every case. But $Q$ need not be stable, not even for disjoint cliques, since labels of one clique in the same row do not exclude each other here, as they do in the proof above. For example, two rows of four labels and two classes, each with two labels in every row, give $Q=\frac18(3x_1^2+4x_1x_2+3x_2^2)$ (\lean{two_classes_not_stable}). If only the weight of a label together with its conflicts is bounded by $1$, the bound is false: take a cycle of six labels of weight $\frac13$, alternately in two rows. Then $Q=\frac13(x_1^2+x_1x_2+x_2^2)$, and the probability is $\frac13<\frac12$ (\lean{hexagon}, \lean{hexagon_Q}).

\lead{A route that fails.} Let $G(x)$ be the sum of $\prod_{v\in S}m(v)x_{i(v)}$ over the sets $S$ without conflicts of \emph{all} sizes. If the conflicts are those of disjoint cliques, each with at most one label in every row, then $G=\prod_j(1+L_j)$ with the linear forms $L_j$ of the cliques, and Gurvits's theorem gives
\begin{equation}\tag{2.1}
p\ \ge\ e^{-n}\inf_{x>0}\frac{G(x)}{x_1\cdots x_n}.
\end{equation}
Under the union condition alone (2.1) can fail. Take $n=59{,}960$ rows of $n$ labels of weight $\frac1n$. Label $j\le n-1$ of every row belongs to clique~$j$, and the last label is \emph{free}. Divide the rows into $724$ clusters of $17$ rows and $57$ clusters of $836$ rows. Two free labels are in conflict if their rows are in the same cluster or in clusters of different sizes. The union condition holds, since there are only $n$ free labels. But $p$ is less than $0.201$ times the right side of (2.1). A choice with $k$ free labels leaves $k-1$ cliques empty, and a set of free labels without conflicts uses clusters of one size only. So the typical number of empty cliques is different for the two sizes, and no single $x$ fits both. This refutes (2.1) and not the conjecture: here $p\ge n!/n^n$ holds, since the choices with exactly one free label have this probability. A short program proves the bound $0.201$ with explicit rational weights in the inequality of the means (Appendix~A).

\lead{Independence is needed.} Choose four bits $X_1,\dots,X_4$ uniformly among those with odd sum, and let $X_1=X_2$ and $X_3=X_4$ be the conflicts. Any three of the bits are independent, every label has conflicts of weight $\frac12$, and the union condition holds. But exactly one of the two conflicts always occurs (\lean{four_bits}). So a proof for $n\ge4$ has to use more than the independence of any three rows.

\lead{Search for counterexamples.} In $37$ runs of simulated annealing with exact counting, for $3\le n\le6$ and from starts of several kinds, no count went below the conjecture. Every run ended in a disjoint union of cliques, the case of Theorem~2.1. For three labels in each row the least counts found were $6,9,12,17$ for $n=3,4,5,6$, with the bounds $6$, $7.6$, $9.3$, $11.3$. The search was not exhaustive for any size. The table of values is in the README of the programs (Appendix~A).

\stitle{3}{Three, four and five rows}

We prove Theorem~1.2 in the weighted form. Let $p$ be the probability of no conflict. In the case of equality we shall find two properties of the conflicts. They give the classes, for every number of rows:

\lem{3.1}{weighted_iff} \emph{Let $n\ge3$. Suppose that every label has neighbours of weight $\frac1n$ in each other row, and that $x\sim y$ and $y\sim z$ imply $x\sim z$ for labels $x,y,z$ of three different rows, where $\sim$ means conflict. Then the labels fall into $n$ classes, each with weight $\frac1n$ in every row, and two labels of different rows are in conflict exactly if they are in the same class.}\upr

\pf Let $x,x'$ be labels of one row with a common neighbour $y$. In every row without $x$ and $y$ the sets $N(x)$ and $N(x')$ lie in $N(y)$, by the second property, and all three have weight $\frac1n$ there. So $N(x)$ and $N(x')$ agree in these rows. They have a common neighbour in one of them, and by the same argument they agree in the row of $y$ too. Hence two labels of one row have the same neighbours or no common one. Let the class of $x$ consist of $N(x)$ and the labels of the row of $x$ with the same neighbours as~$x$. For $y\in N(x)$ these labels are the neighbours of $y$ in the row of $x$, so their weight is $\frac1n$, and every label of $N(x)$ has the same class as $x$. So the classes are disjoint, and there are $n$ of them.\pmark

\subsection*{3.1\quad Three rows}

We show that $p\ge\frac29$. For a label $x$ let $b$ and $c$ be the weights of $N(x)$ in the two other rows, and $m(x)=b+c$. (In Section~3.1, $m(x)$ always means $m(N(x))$.) Sums $\sum_x$ run over the labels of all three rows and are weighted, so $\sum_x1=3$. Conflicts are unordered pairs, weighted by the product of the two weights.
For a conflict $xu$ put
\[
g(x,u)=m(N(x)\cap N(u)),\qquad s(x,u)=1-m(x)-m(u)+g(x,u).
\]
The union condition says $s\ge0$. Let $e$ be the expected number of conflicts in the random choice, $P_2$ the probability of exactly two, and $T$ the probability of three. If $N(x)$ is not empty, then $m(x)\le1$.

\lead{Step 1: an identity.} Let $Q=\sum_x(m(x)-\frac23)^2$, $R=\sum_x(b-c)^2$ and $\sigma=\sum_{xu}s(x,u)$, the last sum over the conflicts. Counting pairs and triples gives $\sum_xm(x)=2e$, $\sum_xbc=P_2+3T$, $\sum_{xu}g(x,u)=3T$, and $p=1-e+P_2+2T$. Moreover
\[
\sum_xm(x)^2=\sum_{xu}(m(x)+m(u))=e+3T-\sigma .
\]
Hence $Q=\frac43-\frac53e+3T-\sigma$ and $R=\sum_x(m(x)^2-4bc)=e-9T-4P_2-\sigma$, and therefore
\begin{equation}\tag{3.1}
p-\tfrac29=\tfrac1{36}\bigl(21\,Q+20\,\sigma+32\,P_2-R\bigr).
\end{equation}
It remains to show $R\le21Q+20\sigma+32P_2$. Only $R$, the imbalance between $b$ and $c$, has the wrong sign.

\lead{Step 2: a share for every label.} We split $21Q+20\sigma+32P_2$ over the labels $x$ as follows.
\entry{$Q$}{Since $\sum_x\sum_{u\in N(x)}(m(u)-\frac23)^2=\sum_um(u)(m(u)-\frac23)^2$, with weights throughout, we may give $x$ the amount $(1-m(x))(m(x)-\frac23)^2$ and the sum of $(m(u)-\frac23)^2$ over $u\in N(x)$.}
\entry{$\sigma$}{Give $x$ half of $s(x,u)$ for every $u\in N(x)$.}
\entry{$P_2$}{Give $x$ the weight of the pairs in $N(x)$, one label in each other row, that are not in conflict. If $y$ runs over the part of $N(x)$ of weight $b$, this is the sum of $c-g(x,y)$. It is also the sum of $b-g(x,z)$ over the part of weight $c$. We take half of each.}

Fix $x$, and let $y$ be in the part of weight $b$. Put $h=c-g(x,y)\ge0$ and $s=s(x,y)\ge0$. Then $m(y)=1-m(x)+g(x,y)-s=1-b-h-s$. With $t=h+s$ and $D=\frac13-b\le\frac13$, the label $y$ contributes
\[
21(D-t)^2+10s+16h\ \ge\ 21(D-t)^2+10t\ =\ 19D^2+21\bigl(t-\tfrac27D\bigr)^2+\tfrac27D^2+30t\bigl(\tfrac13-D\bigr)\ \ge\ 19D^2 .
\]
The other part is treated in the same way, with $c$ in place of $b$. Let $a=1-b-c$. We have $a\ge0$ and $m(x)-\frac23=\frac13-a$, so the share of $x$ is at least
\[
21a\bigl(a-\tfrac13\bigr)^2+19b\bigl(b-\tfrac13\bigr)^2+19c\bigl(c-\tfrac13\bigr)^2\ \ge\ 19\,S,\qquad
S=a\bigl(a-\tfrac13\bigr)^2+b\bigl(b-\tfrac13\bigr)^2+c\bigl(c-\tfrac13\bigr)^2 .
\]

\lead{Step 3: $19S\ge(b-c)^2$ whenever $a,b,c\ge0$ and $a+b+c=1$.} Let $M=a^2+b^2+c^2$. Then
\[
S=a(a-M)^2+b(b-M)^2+c(c-M)^2+\bigl(M-\tfrac13\bigr)^2 .
\]
The first three terms are the variance of a variable with values $a,b,c$ and probabilities $a,b,c$. It equals $ab(a-b)^2+bc(b-c)^2+ca(c-a)^2\ge bc(b-c)^2$. Also $M-\frac13=\frac13\bigl((a-b)^2+(b-c)^2+(c-a)^2\bigr)\ge\frac12(b-c)^2$. So
\[
S\ \ge\ (b-c)^2\bigl(bc+\tfrac14(b-c)^2\bigr)=\tfrac14(b-c)^2(b+c)^2 .
\]
If $b+c\ge\frac12$, this is at least $\frac1{16}(b-c)^2$. If $b+c<\frac12$, then $a>\frac12$ and $S\ge a(a-\frac13)^2>\frac1{72}$, while $\frac1{19}(b-c)^2<\frac1{76}$. This proves Step~3. Summing over $x$ gives $R\le21Q+20\sigma+32P_2$, and $p\ge\frac29$ by (3.1).

\lead{Equality.} Let $p=\frac29$. Then $19S=(b-c)^2$ for every label. Step~3 is strict unless $b+c\ge\frac12$, $b=c$ and $S=0$. Now $S=0$ forces $a,b,c\in\{0,\frac13\}$, so $a=b=c=\frac13$. Hence every label has neighbours of weight $\frac13$ in each other row, and $Q=R=0$. By (3.1) also $P_2=0$: any two labels of $N(x)$ in different rows are in conflict. Lemma~3.1 gives the three classes. For equal weights $1/r$ this is the statement of Theorem~1.2.\pmark

\lead{Relation to triangle densities.} In the complementary graph, $p$ is the density of triangles in a tripartite graph. If $b=c$ for every label, the theorem is close to a result of Bondy, Shen, Thomass\'e and Thomassen \cite[Theorem~4]{BSTT}: a tripartite graph in which every vertex has equally many neighbours in the two other parts has a triangle if two of its densities add up to more than~$1$. A small change in their proof then gives $p\ge\frac29$. What Steps~2 and~3 add is the control of the term $R$, that is, of labels with $b\ne c$. A bound $\frac23$ on the degrees alone, as in the extreme case, does not give $\frac29$: there are three rows of three labels with at most two conflicts at each label and only three independent transversals.

\subsection*{3.2\quad Four and five rows}

For $n=4$ and $n=5$ there is an inequality for all weighted conflict graphs in which the union condition enters through one simple term. Let $m_j(x)$ be the weight of $N(x)$ in row $j$, and let $D(x)=\sum_j\bigl(m_j(x)-\frac1n\bigr)^2$, summed over the other rows. Take a random order of the rows. Let $x$ and $x'$ be independent random labels of the first row, and $y$ a random label of the second.

\stmt{THEOREM 3.2} \emph{Let $n=4$, $\kappa=\frac{13}2$ and $\varepsilon=\frac{64}{66825}$, or $n=5$, $\kappa=\frac{154}{25}$ and $\varepsilon=\frac{65536}{256111875}$. For every weighted conflict graph on $n$ rows, with or without the union condition,}
\begin{equation}\tag{3.2}
p\ \ge\ \frac{n!}{n^n}+\kappa\,\mathbf E\bigl[\mathbf 1[x\sim y,\ x'\sim y]\,\bigl(1-m(N(x)\cup N(y))\bigr)\bigr]+\varepsilon\,\mathbf E\,D(x)^2.
\end{equation}
\flushend{\footnotesize\color{muted}[\textcolor{clay}{\sffamily Lean: \lean{OneInequalityCheck.four_rows}, \lean{five_rows}}]}

Under the union condition the last two terms are not negative, and $p\ge n!/n^n$.

\lead{Equality.} Let the union condition hold and let $p=n!/n^n$. Then $D(x)=0$, so every label has neighbours of weight $\frac1n$ in each other row. Let $x\sim y$ and $y\sim z$ for labels of three different rows, and suppose that $x$ and $z$ are not in conflict. Then $N(x)$ has weight $\frac{n-1}n$ and contains neither $z$ nor a label from the row of~$x$. In that row $N(y)$ has weight $\frac1n$, and $z\in N(y)$. So $m(N(x)\cup N(y))\ge\frac{n-1}n+\frac1n+m(\{z\})>1$, against the union condition. Hence $x\sim z$, and Lemma~3.1 gives the $n$ classes. This proves Theorem~1.2.\pmark

\lead{The certificates.} We prove (3.2) by writing the difference of its two sides as a sum of terms that are not negative. A computer found the terms, by semidefinite programming. This is the method of Razborov's flag algebras \cite{Raz} for a fixed number of rows, as in \cite[Section~9]{AD}.

A \emph{pattern} consists of some labels, each assigned to one of the $n$ rows, and prescribes for some or all pairs of labels of different rows whether they are in conflict. Take a random order of the rows and independent random labels from the rows that the pattern prescribes. The \emph{density} of the pattern is the probability that these labels have the prescribed conflicts and non-conflicts. The same label may be drawn twice. Both certificates have the form
\begin{equation}\tag{3.3}
p-\frac{n!}{n^n}=\sum_s\mathbf E\bigl[\mathbf 1_{F_s}\,\varphi_s^{\mathsf T}Y_s\,\varphi_s\bigr]
+\sum_ic_i\,\mathbf E\bigl[\mathbf 1_{H_i}\bigl(1-m(N(x_i)\cup N(y_i))\bigr)\bigr]+\sum_jc'_j\,\mathbf P(H'_j).
\end{equation}
\entry{1.}{$F_s$ is a pattern of a few labels, the \emph{root}. The entries of the vector $\varphi_s$ are linear combinations of conditional probabilities, given the root and the order of the rows, of patterns that one or two further random labels form with it. The matrices $Y_s$ are positive semidefinite.}
\entry{2.}{The $H_i$ are patterns, and $x_i,y_i$ are two of their labels that are in conflict. In (3.2) there is only one such term: $H_1$ is $x\sim y$, $x'\sim y$, and $c_1=\kappa$.}
\entry{3.}{The $H'_j$ are patterns, and $c'_j>0$.}

All terms involve at most $n+1$ labels, since the quadratic forms multiply two conditional probabilities.

\emph{Four rows.} The roots have one, three and three labels, and the matrices have orders $8$, $11$ and $6$. There are $32$ patterns $H'_j$. The root of the first form is one label~$x$, and $D(x)$ is a combination of its functions. The matrix stays positive definite if $\varepsilon D(x)^2$ is taken out.

\emph{Five rows.} The roots are two labels: $x,x'$ in one row; two labels of different rows without conflict, twice; and two labels in conflict. The matrices have orders $19$, $34$, $22$ and $34$. There are $2{,}567$ patterns $H'_j$. Here $\frac\varepsilon2\bigl(D(x)+D(x')\bigr)^2$ can be taken out of the first form, and its mean is at least $\varepsilon\,\mathbf E\,D(x)^2$.

\lead{How they are checked.} Expand every term into products of conflict indicators, average over the orders of the rows and compare the coefficients. There is one coefficient for each graph without isolated labels on at most $n+1$ labels in at most $n$ rows, up to renaming labels and rows and with the empty graph included: $116$ for $n=4$ and $1{,}518$ for $n=5$. The two sides of (3.3) agree at each of them. All numbers are rational, and the signs are checked exactly too. Lean's kernel does this, and separate programs do it again.

Version~4 of this paper also has other certificates of the form (3.3), with $86$ union terms for $n=4$ and $847$ for $n=5$. They are correct, but they are longer, and equality was harder to read off from them.

\lead{Degrees are not enough.} In the extreme case for $n=4$ every label has conflicts of weight $\frac34$. Such a bound on the degrees alone does not even give one independent transversal. Take four rows with labels $a,b,c$, and let both labels of each pair on the left be in conflict with both labels on the right:
$\{1c,4c\}$ and $\{2b,3b\}$; $\{2a,2c\}$ and $\{3a,3c\}$; $\{1a,1b\}$ and $\{4a,4b\}$. Every label has conflicts of weight only $\frac23$. By the second pair of sets, a transversal without conflicts contains $2b$ or $3b$. So it contains neither $1c$ nor $4c$, which contradicts the third. For all $n\ge4$ there are such examples with degrees below $(n-1)r/n$ \cite[Theorem~1.1]{TZ}.

\lead{The weight of the union terms.} The terms with $c_i$ in (3.3) use the union condition. Their total weight in the extreme case is forced, for every $n$.

\stmt{LEMMA 3.3} \emph{Suppose that (3.3) holds for all weighted conflict graphs on $n$ rows, with $Y_s$ positive semidefinite, $c_i,c'_j\ge0$ and at most $n+1$ labels in every term. Let $\mathbf P_n$ be the density for $n$ disjoint cliques with weight $\frac1n$ in every row. Then, with $h_n=1+\frac12+\dots+\frac1n$,}
\[
\sum_ic_i\,\mathbf P_n(H_i)=n(h_n-1)\,\frac{n!}{n^n}.
\]
\flushend{\footnotesize\color{muted}[\textcolor{clay}{\sffamily Lean: \lean{UnionWeightCheck.union_weight}}]}

\pf Take $k$ disjoint cliques with weight $t=\frac1k$ in every row. Both sides of (3.3) are then polynomials in $t$. They agree at $t=\frac1k$ for every $k\ge1$, so they are equal, for real $t$ too. The left side is $\prod_{j<n}(1-jt)-n!/n^n$, with derivative at $t=\frac1n$
\[
-\frac{n!}{n^n}\sum_{j<n}\frac{j}{1-j/n}=-n^2(h_n-1)\,\frac{n!}{n^n}.
\]
\emph{Union terms.} For $x_i,y_i$ in one clique, $N(x_i)\cup N(y_i)$ is the whole clique, of weight $nt$. So these terms are $c_i\,\mathbf P(H_i)(1-nt)$, where $\mathbf P(H_i)$ is a polynomial in $t$. Move them to the left side.

\emph{The other terms are not negative for all real $t$ near $\frac1n$.} The probability that some labels fall into cliques according to a given partition with $m$ parts is a power of $t$ times $\prod_{j<m}(1-jt)$. For $m\le n$ this is positive near $\frac1n$. A root has at most $n-1$ labels, since each $\varphi_s$ needs a further label. So the squares, split according to the partition of the root, are not negative. The density of a pattern that leaves pairs open is a sum of densities of patterns that do not, so let $H'_j$ prescribe every pair. Only the partition of $n+1$ labels into $n+1$ parts has the factor $1-nt$. If it fits $H'_j$, there are no conflicts in $H'_j$. Two of the labels share a row, and with these two in one part the partition fits too. The two probabilities have the sum $\bigl(1-(n-1)t\bigr)\prod_{j<n}(1-jt)>0$.

So the new left side is not negative near $\frac1n$, and at $\frac1n$ it is $0$. Hence its derivative $-n^2(h_n-1)\,n!/n^n+n\sum_ic_i\,\mathbf P_n(H_i)$ at $\frac1n$ is~$0$.\pmark

The values are $\frac{13}{32}$ for $n=4$ and $\frac{154}{625}$ for $n=5$. In (3.2) the pattern of the union term has $\mathbf P_n(H_1)=n^{-2}$. So in a proof of (3.2) by a certificate (3.3) with at most $n+1$ labels in every term, $\kappa$ has to be $n^3(h_n-1)\,n!/n^n$. These are the two factors in Theorem~3.2. In (3.1) the weight of the term $\frac{20}{36}\sigma$, in the same sense, is $\frac59$, the number of the formula for $n=3$. Also, $\prod_{j<n}(1-jD/n)$ grows at this rate when $D$ decreases from~$1$. This suggests Question~9.6.

\lead{More rows.} For disjoint cliques (3.3) contains a proof of van der Waerden's bound for $4\times4$ and $5\times5$ matrices. For $4\times4$ it is due to Eberlein and Mudholkar \cite{EM}. Li, Xiong and Yang \cite{LXY} recently proved a more general inequality, Dittert's conjecture for $n=4$, also with an exact certificate of squares, and verified it in Lean. A proof for all $n$ is announced in \cite{DDSWY}. We do not know whether $n+1$ labels at a time are enough for every $n$. But the single union term of (3.2) with $\kappa=n^3(h_n-1)\,n!/n^n$ is not enough for $n\ge10$, and for $n\ge13$ it is not enough with any factor.

\stmt{PROPOSITION 3.4} \emph{Let $n\ge10$ and $\varepsilon=0$. If $\kappa=n^3(h_n-1)\,n!/n^n$, there is a weighted conflict graph on $n$ rows for which (3.2) is false. For $n\ge13$ there is one for every $\kappa\ge0$.}\flushend{\footnotesize\color{muted}[\textcolor{clay}{\sffamily Lean: \lean{one_term_fails}, \lean{one_term_fails_all}}]}

\pf In all examples the labels fall into classes, and labels are in conflict if they are in the same class and in different rows.

Let $n\ge13$. Nine rows have eight classes of weight $\frac18$, two pairs of rows have three classes of weight $\frac13$ each, and every other row is a single label without conflicts. Two of the nine rows always share a class, so $p=0$. For $x,y$ in conflict $m(N(x)\cup N(y))$ is the weight of their class, $\frac98$ in the nine rows and $\frac23$ in a pair. So the expectation in (3.2) is
\[
\frac1{n(n-1)}\Bigl(-\frac9{64}+\frac4{27}\Bigr)>0,
\]
and the right side of (3.2) is at least $n!/n^n$ for every $\kappa\ge0$.

Let $n=9+e$ with $e=1,2,3$. Nine classes meet all rows, and there are $e$ more. Each of these has four rows of its own, with weight $\frac9{40}$ in it and $\frac{31}{360}$ in each of the nine. The other $9-3e$ rows have weight $\frac19$ in each of the nine. A choice without conflict is a bijection between the rows and the classes, so
\[
p=9!\,\Bigl(4\cdot\frac9{40}\Bigr)^e\Bigl(\frac{31}{360}\Bigr)^{3e}\Bigl(\frac19\Bigr)^{9-3e}.
\]
With the given $\kappa$ the right side of (3.2) is larger, by more than $0.009$, $0.05$ and $0.15$ times $n!/n^n$ for $n=10,11,12$.\pmark

For $6\le n\le9$ we do not know whether (3.2) holds with this $\kappa$ and $\varepsilon=0$.

\subsection*{3.3\quad Three or four rows out of $n$}

For $n$ rows let $q_k$ be the probability of no conflict between the labels chosen in $k$ of the rows, averaged over all sets of $k$ rows. So $q_n=p$, and Conjecture~1.1 is the case $k=n$ of
\begin{equation}\tag{3.4}
q_k\ \ge\ \prod_{j<k}\Bigl(1-\frac jn\Bigr).
\end{equation}
If the labels fall into $n$ classes of weight~$1$, with conflicts inside the classes, then $q_k$ is a mean of subpermanents of a doubly stochastic matrix. In this case (3.4) was conjectured by Tverberg and proved by Friedland (see \cite{FG}).

\stmt{THEOREM 3.5} \emph{Under the union condition \textup{(3.4)} holds for $k=3$ and $k=4$, for every $n\ge k$. If $n\ge4$ and equality holds in one of the two cases, the labels fall into $n$ classes, each with weight $\frac1n$ in every row, and two labels of different rows are in conflict exactly if they are in the same class.}\flushend{\footnotesize\color{muted}[\textcolor{clay}{\sffamily Lean: \lean{free_three_le}, \lean{free_three_eq_iff}, \lean{free_four_le}, \lean{free_four_eq_iff}}]}

For $n=k$ this is Theorem~1.2. So let $n>k$. Conversely, such classes give equality.

\lead{Notation.} Let $m_i(x)$ be the weight of $N(x)$ in row $i$ and $m_y(x)$ its weight in the row of $y$. Put $d(x)=\sum_im_i(x)$ and $e_k(x)=\sum_im_i(x)^k$. We write $\langle f\rangle$ for the weighted sum of $f(x)$ over all labels, so $\langle1\rangle=n$, and $\sum_{x\sim y}$ for the weighted sum over all ordered pairs in conflict. For $x\sim y$ let $g_i(x,y)$ be the weight of $N(x)\cap N(y)$ in row~$i$, $g=\sum_ig_i$, and
\[
s(x,y)=1-m(N(x)\cup N(y))\ge0 .
\]
Let $h(x,y)$ be the weight of the labels of $N(y)$ that lie outside the row of $x$ and are not in conflict with~$x$. Since $N(x)$ has no label in the row of~$x$,
\begin{equation}\tag{3.5}
d(x)+m_x(y)+h(x,y)+s(x,y)=1\qquad(x\sim y).
\end{equation}
Put $t=\langle d\rangle$, $I_2=\langle d^2\rangle$, $I_3=\langle d^3\rangle$, $J=\langle e_2\rangle$, $U=\sum_{x\sim y}s(x,y)$, $H=\sum_{x\sim y}h(x,y)$ and $V=I_2-t^2/n=\langle(d-t/n)^2\rangle$. The sum of (3.5) over all conflicts is $I_2+J+H+U=t$. By the Cauchy--Schwarz inequality $e(x)=e_2(x)-\frac{d(x)^2}{n-1}\ge0$. With $E_0=\langle e\rangle=J-\frac{I_2}{n-1}$ we get
\begin{equation}\tag{3.6}
t\,(n-1-t)=nV+(n-1)(U+H+E_0).
\end{equation}
In particular $t\le n-1$. As $q_2=1-\frac t{n(n-1)}$, this is (3.4) for $k=2$.

\lead{Three rows.} Let $F_3=n(n-1)(n-2)\,q_3$, the weight of the ordered triples of labels in different rows without conflicts. By inclusion and exclusion it is $n(n-1)(n-2)-3(n-2)t+3(I_2-J)-\sum_{x\sim y}g$. Here $g=s-1+d(x)+d(y)$, so $\sum_{x\sim y}g=2I_2-t+U$. With $J=t-I_2-H-U$,
\begin{equation}\tag{3.7}
F_3=n(n-1)(n-2)-(3n-4)\,t+4I_2+2U+3H .
\end{equation}
Since $I_2=t^2/n+V$, this is at least $n(n-1)(n-2)-(3n-4)t+4t^2/n$. For $n\ge4$ this convex function of $t$ has the derivative $-3n+12-\frac8n<0$ at $t=n-1$, so on $[0,n-1]$ it is smallest there, with the value $\frac{(n-1)^2(n-2)^2}n$. This is (3.4) for $k=3$. Equality needs $t=n-1$, and by (3.6) then $V=U=H=0$.

\lead{Four rows: an identity.} Let $F_4=n(n-1)(n-2)(n-3)\,q_4$. We need four more sums:
\[
B=\langle d\,e_2\rangle,\quad M=\sum_{x\sim y}d(x)m_x(y),\quad E_1=\sum_{x\sim y}\sum_im_i(x)m_i(y),\quad
X_b=t^2-4\sum_iA_i^2+2\sum_{i\ne j}a_{ij}^2 ,
\]
where $a_{ij}$ is the probability of a conflict between rows $i$ and $j$, and $A_i=\sum_ja_{ij}$. For every system, with or without the union condition,
\begin{equation}\tag{3.8}
\begin{aligned}
F_4={}&n(n-1)(n-2)(n-3)-(6n^2-22n+21)\,t+(16n-45)\,I_2+3X_b\\
&+15B+15M+3E_1+(8n-15)\,U+(9n-18)\,H+3\sum_{x\sim y}d(x)s(x,y)+S ,
\end{aligned}
\end{equation}
where $S\ge0$ under the union condition: with $N'$ defined below,
\[
\begin{aligned}
S=N'+3\sum_{x\sim y}\Bigl[&\bigl(d(x)+3m_y(x)\bigr)s(x,y)+d(x)h(y,x)\\
&+2m_y(x)\bigl(h(x,y)+h(y,x)\bigr)+\sum_im_i(x)\bigl(m_i(y)-g_i(x,y)\bigr)\Bigr].
\end{aligned}
\]

\emph{Proof of} (3.8). Let $x,y,z$ be labels of three rows without conflicts, and $w$ a label of a fourth row that is in conflict with $k$ of them. Since $\mathbf 1[k=0]=1-k+(k-1)^+$, we have $F_4=(n-3)F_3-3X+N'$, where $X$ is the weight of the quadruples $(x,y,z,w)$ with $w\sim x$, and $N'\ge0$ is the sum of $(k-1)^+$. Fix $x$ and the rows $i\ne j$ of $y$ and $z$. The labels $w$ have weight $d-m_i-m_j$, and the pairs $y,z$ have weight $(1-m_i)(1-m_j)-a_{ij}$ plus that of the pairs $y\sim z$ with $x\sim y$ or $x\sim z$. The sum over $x$, $i$ and $j$ is $X=X_a-X_b+2P-Q$, with
\[
X_a=(n-2)(n-3)\,t-2(n-3)I_2+I_3+2(n-3)J-3B+2\langle e_3\rangle .
\]
Here $P$ is the weight of the paths $w\sim x\sim y\sim z$ in four different rows, and $Q$ that of those with also $x\sim z$. Counted from the conflict $x\sim y$,
\begin{align*}
P&=\sum_{x\sim y}d(x)d(y)-2M+\sum_{x\sim y}m_y(x)m_x(y)-E_1,\\
Q&=\sum_{x\sim y}\Bigl[\bigl(d(x)-m_y(x)\bigr)g(x,y)-\sum_im_i(x)g_i(x,y)\Bigr].
\end{align*}
In $Q$ put $g=s-1+d(x)+d(y)$. Now multiply (3.5) by $m_y(x)$, and (3.5) with $x,y$ exchanged by $d(x)$ and by $m_y(x)$, and sum over the conflicts:
\begin{align*}
\sum_{x\sim y}m_y(x)m_x(y)&=J-B-\sum_{x\sim y}m_y(x)\bigl(s(x,y)+h(x,y)\bigr),\\
\sum_{x\sim y}d(x)d(y)&=I_2-B-\sum_{x\sim y}d(x)\bigl(s(x,y)+h(y,x)\bigr),\\
\langle e_3\rangle&=J-M-\sum_{x\sim y}m_y(x)\bigl(s(x,y)+h(y,x)\bigr).
\end{align*}
Put all this together, with (3.7) and $J=t-I_2-H-U$. Then $I_3$ cancels, and (3.8) is what remains.\pmark

\lead{Four rows: bounds.} Let the union condition hold and $n\ge5$. By (3.5), $d(x)\le1$ for every label. We use five facts.
\entry{1.}{Multiplying (3.5) by $d(x)$ gives $M=I_2-I_3-\sum_{x\sim y}d(x)\bigl(s(x,y)+h(x,y)\bigr)$. The part of the sum with $h$ is at most~$H$, and that with $s$ at most~$U$.}
\entry{2.}{$B=\frac{I_3}{n-1}+E$ with $E=\langle d\,e\rangle\ge0$.}
\entry{3.}{As $m_i(x),m_i(y)\ge g_i$ and $g_i^2\ge\frac{2g_i}n-\frac1{n^2}$, summed over the $n-2$ other rows, $E_1\ge\frac2n(2I_2-t+U)-\frac{n-2}{n^2}t$.}
\entry{4.}{$\sum_ja_{ij}^2\ge\frac{A_i^2}{n-1}$ and $\sum_iA_i^2\le I_2$, so $X_b\ge t^2-\bigl(4-\frac2{n-1}\bigr)I_2$.}
\entry{5.}{Expand $d^3$ about the mean $\frac tn$. As $(d-\frac tn)^3\le(1-\frac tn)(d-\frac tn)^2$, we get $I_3\le\frac{t^3}{n^2}+\bigl(1+\frac{2t}n\bigr)V$.}

Put these and $I_2=\frac{t^2}n+V$ into (3.8). With $\gamma=\frac{15(n-2)}{n-1}$ the result is
\begin{equation}\tag{3.9}
F_4\ \ge\ G(t)+c(t)\,V+15E+\bigl(8n-27+\tfrac6n\bigr)U+(9n-33)H,
\end{equation}
\begin{align*}
c(t)&=16n-42+\tfrac{12}n+\tfrac6{n-1}-\gamma\bigl(1+\tfrac{2t}n\bigr),\\
G(t)&=n(n-1)(n-2)(n-3)-\bigl(6n^2-22n+21+\tfrac9n-\tfrac6{n^2}\bigr)t\\
&\quad+\bigl(19-\tfrac{42}n+\tfrac{12}{n^2}+\tfrac6{n(n-1)}\bigr)t^2-\tfrac{\gamma}{n^2}t^3 .
\end{align*}
The number to be reached is $F^*=\frac1{n^2}(n-1)^2(n-2)^2(n-3)^2$. One checks that $G(t)-F^*=(n-1-t)\,q(t)$ with
\[
q(t)=\tfrac{\gamma}{n^2}t^2-\bigl(19-\tfrac{57}n+\tfrac{42}{n^2}+\tfrac6{n(n-1)}\bigr)t+6n^2-41n+97-\tfrac{96}n+\tfrac{36}{n^2} .
\]

\emph{The case $n\ge6$.} The function $q$ is convex, and $q'(n-1)=-19+\frac{87}n-\frac{102}{n^2}-\frac6{n(n-1)}<0$. So on $[0,n-1]$ it is at least $q(n-1)$, and with $l=n-6$
\[
n^2q(n-1)=6l^4+84l^3+404l^2+714l+216>0 .
\]
Also $c(t)>16n-87>0$. Hence $F_4\ge F^*$, and equality needs $t=n-1$ and $V=U=H=0$.

\emph{The case $n=5$.} Here $F^*=\frac{576}{25}$, $c(t)=30.65-4.5\,t>0$, and the factors of $U$ and $H$ are $14.2$ and~$12$. Let $\pi=-q=-0.45\,t^2+9.58\,t-24.24$. This increases on $[0,4]$, and $\pi(2.9)<0$. Where $\pi(t)\le0$ we are done. Otherwise $t>2.9$, and (3.6) pays for the deficit $(4-t)\pi$. For this we bound $E_0$. If $d(x)\ge\frac12$, then $e\le2de$. If $d=d(x)<\frac12$, then $e\le\frac34d^2$, as $e_2\le d^2$, and $(1-2d)d^2\le\frac1{27}$. So in every case
\[
e\ \le\ 2de+\frac1{36}\,\frac{(\frac t5-d)^2}{(\frac t5-\frac12)^2},\qquad\text{and hence}\quad E_0\le2E+\frac{25}{36}\,\frac V{(t-\frac52)^2}.
\]
By (3.6)
\[
(4-t)\,\pi=\frac\pi t\,(5V+4U+4H+4E_0)\le\frac\pi t\Bigl(\Bigl(5+\frac{25}{9(t-\frac52)^2}\Bigr)V+8E+4U+4H\Bigr).
\]
This is at most $c(t)V+15E+14.2\,U+12H$. For $E$: $15t-8\pi=3.6\,t^2-61.64\,t+193.92$ decreases on $[0,4]$ to $4.96$. For $U$ and $H$: $4\pi\le27.52<34.8<12t$. For $V$ put $r=4-t<1.1$; then
\begin{align*}
\bigl(t-\tfrac52\bigr)^2\bigl(t\,c(t)-5\pi\bigr)-\tfrac{25}9\pi&=\bigl(\tfrac32-r\bigr)^2(16.2+35.25\,r-2.25\,r^2)-\tfrac{25}9(6.88-5.98\,r-0.45\,r^2)\\
&>17.33+r\,(47.3-93.4\,r+39.5\,r^2)>17.33-8.8>0 .
\end{align*}
So $F_4\ge F^*$. All these comparisons are strict. If $F_4=F^*$ and $t<4$, then $\pi\ge0$, so $t>2.9$ and $V=U=H=E=0$, hence $E_0=0$, against (3.6). So again $t=n-1$, and by (3.6) $V=U=H=0$.\pmark

\lead{Equality.} In all cases of equality $t=n-1$ and $V=U=H=0$. So $d(x)=\frac{n-1}n$ for every label, and $s=h=0$ for all conflicts. By (3.5) every label $y$ has neighbours of weight $\frac1n$ in each row in which it has any. As $d(y)=\frac{n-1}n$, these are all other rows. And $h=0$ says that $x\sim y$ and $y\sim z$ imply $x\sim z$ for labels of three different rows. Lemma~3.1 gives the $n$ classes.\pmark

The Lean proof has the same plan. But it does not derive the identity step by step: Lean's kernel compares the coefficients of all patterns of four labels.

\subsection*{3.4\quad From $k-1$ to $k$ rows}

The quotients of the bounds in (3.4) are the numbers $1-\frac{k-1}n$. For three and four rows we can prove the single steps, which is stronger than Theorem~3.5.

\stmt[clay]{THEOREM 3.6} \emph{Under the union condition}
\begin{align*}
q_3&\ge\bigl(1-\tfrac2n\bigr)\,q_2\quad\text{\emph{for} }n\ge3,&
q_4&\ge\bigl(1-\tfrac3n\bigr)\,q_3\quad\text{\emph{for} }n\ge6 .
\end{align*}
\emph{For $n\ge4$ there is equality only for the $n$ classes of Theorem~3.5. For $n=3$ the first inequality says}
\begin{equation}\tag{3.10}
p\ \ge\ \tfrac13-\tfrac19\,e,
\end{equation}
\emph{where $e$ is the expected number of conflicts. Here equality holds exactly for the three classes, with $p=\frac29$ and $e=1$, and for the} cyclic system\emph{, with $p=\frac14$ and $e=\frac34$: every row $i$ is divided into two parts $X_{i,i+1}$ and $X_{i,i-1}$ of weight $\frac12$, indices modulo~$3$, and the conflicts are all pairs between $X_{i,i+1}$ and $X_{i+1,i}$.}\flushend{\footnotesize\color{muted}[\textcolor{clay}{\sffamily written proof, not formalized; $n=3$ with a certificate checked by a program}]}

For three rows of $r$ labels with $E$ conflicts in all, (3.10) says that there are at least $\frac13r^3-\frac19rE$ independent transversals. As $e\le1$, this contains the bound $\frac29r^3$.

\lead{Matrices.} For $n$ classes of weight~$1$ let $A$ be the doubly stochastic matrix of their weights in the rows, and $\sigma_k$ the sum of the permanents of its $k\times k$ submatrices. Then $\sigma_k=\binom nkq_k$, and $q_k\ge(1-\frac{k-1}n)q_{k-1}$ is the inequality $\sigma_k\ge\frac{(n-k+1)^2}{nk}\,\sigma_{k-1}$, conjectured by Holens and by {\DJ}okovi\'c. {\DJ}okovi\'c proved it for $k\le3$~\cite{Dj}, and Wanless showed that it is false in general~\cite{Wa}; see \cite[Section~3.4]{Tr}. So the steps cannot all be true for our systems either. Theorem~3.6 extends known cases from matrices to arbitrary conflicts. The cyclic system is the matrix $\frac12(I+C)$ with the permutation matrix $C$ of a cycle of length~$3$. We did not find this case of equality in the literature.

\lead{From two to three rows, $n\ge4$.} We have $n(n-1)q_2=n(n-1)-t$. By (3.7) and $I_2=\frac{t^2}n+V$,
\[
F_3-\frac{(n-2)^2}n\bigl(n(n-1)-t\bigr)=(n-1-t)\Bigl(2(n-2)-\frac{4t}n\Bigr)+4V+2U+3H .
\]
As $t\le n-1$, the second factor is at least $2n-8+\frac4n>0$. So the left side is not negative, and it is $0$ only if $t=n-1$ and $V=U=H=0$. The end of Section~3.3 gives the classes.

\lead{From three to four rows.} Put $\lambda=\frac{(n-3)^2}n$. The claim is $F_4\ge\lambda F_3$. Take (3.9) for $F_4$ and (3.7) for $F_3$. The terms in $t$ alone have the value $0$ at $t=n-1$, and we get
\begin{align*}
F_4-\lambda F_3\ \ge\ {}&(n-1-t)\,\tilde q(t)+\bigl(c(t)-4\lambda\bigr)V+15E\\
&+\bigl(6n-15-\tfrac{12}n\bigr)U+\bigl(6n-15-\tfrac{27}n\bigr)H,\\
\tilde q(t)={}&q(t)-\lambda\Bigl(\frac{(n-2)(3n-2)}n-\frac{4t}n\Bigr).
\end{align*}
Here $c(t)-4\lambda\ge12n-63-\frac{36}n>0$. The function $\tilde q$ is convex, and $\tilde q'(n-1)=q'(n-1)+\frac{4\lambda}n<0$, since $\frac{4\lambda}n<4$. With $l=n-6$
\[
n^2\tilde q(n-1)=3l^4+42l^3+189l^2+234l-180 .
\]
For $n\ge7$ this is positive, so $\tilde q>0$ on $[0,n-1]$, and we are done, with equality only for the classes.

\emph{The case $n=6$.} Here $\pi=-\tilde q=-\frac13t^2+\frac{148}{15}t-36$, which increases on $[0,5]$, with $\pi(4.25)<0$ and $\pi(5)=5$. For $t\le4.25$ the right side is positive. Let $t>4.25$. As for $n=5$ in Section~3.3, now with $e\le\frac45d^2$ if $d<\frac12$, we get
\[
E_0\ \le\ 2E+\frac4{135}\,\frac V{(\frac t6-\frac12)^2}\ \le\ 2E+0.69\,V .
\]
Also $\frac\pi t=\frac{148}{15}-\frac t3-\frac{36}t$ increases on $[0,5]$ to the value~$1$. By (3.6), where $\pi>0$,
\[
(5-t)\,\pi=\frac\pi t\,(6V+5U+5H+5E_0)\ \le\ 9.5\,V+10E+5U+5H .
\]
In the bound above the factors of $V$, $E$, $U$ and $H$ are $39.2-4t\ge19.2$, $15$, $19$ and $16.5$. They are larger. In a case of equality therefore $t=5$, or $V=E=U=H=0$ and with them $E_0=0$; then (3.6) gives $t=5$ again.\pmark

\lead{Three rows: the inequality.} We use the notation of Section~3.1. The difference $p+\frac e9-\frac13$ is a sum of $62$ terms with positive rational factors. They are of the kinds in (3.3), with five labels at most: $11$ mean squares, with a root of one or three labels; two mean squares with a pair $x\sim y$ as root and with the factor $s(x,y)$ under the mean; $13$ means of $s(x,y)$ over patterns of four labels, where $x\sim y$ is a conflict of the pattern; and $36$ densities of patterns of five labels. By the union condition none is negative. The identity holds for all systems. It is a comparison of coefficients, which a program does with exact fractions (Appendix~A). The inequality of Section~3.1 for single labels is not enough here: it would have to hold with $8$ in place of~$19$, and it fails at $(a,b,c)=(\frac7{15},\frac8{15},0)$.

\lead{Three rows: equality.} One checks (3.10) for the two systems. Conversely let equality hold. Then all $62$ terms are~$0$. In a square $\varphi^{\mathsf T}Y\varphi$ this gives a linear equation for every entry of~$\varphi$, since at almost every root the linear form in the square vanishes, or the factor~$s$. Together these are linear equations for the $96$ densities of patterns of five labels. Their rank is~$94$, by an exact computation, and the densities of the two systems satisfy them. So the densities are an affine combination of those of the two systems. Hence \emph{every linear function of the densities of patterns with at most five labels that vanishes for both systems vanishes here.} We use this five times. Let $b,c$ and $m(x)=b+c$ be as in Section~3.1, and let means over $x$ run over the labels of all three rows.
\entry{(i)}{The means of $(m-\frac23)^2(m-\frac12)^2$ and of $bc\bigl((b-\frac13)^2+(c-\frac13)^2\bigr)$ are~$0$. So every label has $\{b,c\}=\{\frac13\}$ (type~A), $\{\frac12,0\}$ (type~B) or $\{\frac23,0\}$.}
\entry{(ii)}{The mean of $(b-c)^2-1+\frac32m$ is~$0$. This function is $0$ for the types A and B and $\frac49$ for the third type, which therefore does not occur.}
\entry{(iii)}{The sum $\sum_{xu}s(x,u)$ over the conflicts is~$0$. So $m(x)+m(u)=1+g(x,u)$ for every conflict. If $x$ has type B, its neighbours lie in one row, so it has no common neighbour with~$u$, and $m(u)=\frac12$. So neighbours have the same type. If both have type A, then $g(x,u)=\frac13$, and $x$ and $u$ have the same neighbours in the third row.}
\entry{(iv)}{Let $\alpha_i$ be the weight of the labels of type A in row~$i$. The function $6m-3$ is $1$ for type A and $0$ for type~B, so $\alpha_1\alpha_2+\alpha_1\alpha_3+\alpha_2\alpha_3-\alpha_1-\alpha_2-\alpha_3$ is a linear function of densities of four labels. It vanishes for both systems, hence here. As $\alpha_i\alpha_j\le\frac12(\alpha_i+\alpha_j)$, with equality only for $\alpha_i=\alpha_j\in\{0,1\}$, all labels have type A, or all have type~B.}

If all have type A, let $x\sim y$ and $y\sim z$ for labels of three rows. By (iii), $x$ and $y$ have the same neighbours in the row of $z$, so $x\sim z$. Lemma~3.1 gives the three classes. If all have type B, let $X_{ij}$ be the set of labels of row $i$ with neighbours in row~$j$. The conflicts between $X_{ij}$ and $X_{ji}$, counted from both sides, give $\frac12m(X_{ij})=\frac12m(X_{ji})$. Since $m(X_{ij})+m(X_{ik})=1$ in each row, all six weights are $\frac12$. A label of $X_{ij}$ has neighbours of weight $\frac12$ in $X_{ji}$, so it is in conflict with all of $X_{ji}$. This is the cyclic system.\pmark

\stitle{4}{The search}

The remaining results rest on one search procedure. It is a version of Haxell's argument \cite{H01}, in the form of alternating trees, and it is arranged so that the union condition enters only once, in Lemma~4.2.

\lead{Input.} A set of \emph{marked} labels, a set $\mathcal R$ of rows, called \emph{roots}, and a set $X$ of labels, no two in conflict, with exactly one label in every row that is not a root. In the \emph{vacant} version $X$ has no label in the roots. In the \emph{occupied} version it has one unmarked label in every root. The search tries to put a marked label into a root, so that this row is no longer a root.

\lead{State.} Marked labels $a_1,\dots,a_h$, called \emph{centers}. Let $B_i$ be the set of rows in which $X$ has a label in conflict with $a_i$. We keep the following properties:
\entry{(a)}{the sets $B_1,\dots,B_h$ are not empty, and they are disjoint from each other and from $\mathcal R$;}
\entry{(b)}{$a_i$ lies in a row of $\mathcal R\cup B_1\cup\dots\cup B_{i-1}$;}
\entry{(c)}{no two centers are in conflict.}

Put $B=B_1\cup\dots\cup B_h$ and $\mathcal S=\mathcal R\cup B$. A label in a row of $\mathcal S$ is \emph{covered} if it is in conflict with a center or with a label of $X$ in a row of $\mathcal S$. At the start $h=0$.

\lead{Step.} Take a marked label $y$ in a row of $\mathcal S$ that is not covered. If there is none, stop. Such a $y$ is not in $X$, since the labels of $X$ in $B$ are covered and those in roots are not marked.
\entry{1.}{\emph{If $y$ is in conflict with a label of $X$,} then all such labels lie outside $\mathcal S$. Let $y$ be the next center $a_{h+1}$.}
\entry{2.}{\emph{If not, install $y$:} put it into $X$, in place of the label of $X$ in its row, if there is one. If the row is a root, it stops being a root. Forget all centers and start again. If the row is in $B_j$, remove it from $B_j$ and forget the centers after $a_j$. If $B_j$ is now empty, then $a_j$ has no conflict left with $X$. Forget $a_j$ too, and install it in the same way in its own row.}

The labels of $X$ stay free of conflicts, and (a)--(c) persist. Indeed, a center is not covered when it is chosen, and an installed label is in conflict with no label of $X$ and no remaining center. When $a_j$ is installed after $y$, note that $a_j$ is in conflict with no other center by~(c), and not with $y$, since $y$ was not covered. At any time every row outside $\mathcal R$ contains its original label of $X$ or a marked label.

\stmt{LEMMA 4.1} The search stops, either without roots or in a state in which every marked label in the rows of $\mathcal S$ is covered.\upr
\pf Between two changes of $\mathcal R$ consider the sequence $(|B_1|,\dots,|B_h|,n+1,n+1,\dots)$ with $n+1$ entries. Each step makes it smaller in the lexicographic order: a new center replaces an entry $n+1$ by a smaller one, and an installation lowers some $|B_j|$ and leaves the earlier entries unchanged. And $\mathcal R$ changes at most $n$ times, since it only loses rows.\pmark

\stmt{LEMMA 4.2} Assume the union condition. In any state, the centers and the labels of $X$ in the rows of $B$ are together in conflict with at most $r|B|$ labels.\upr
\pf Let $T_i$ be the set of labels of $X$ in the rows of $B_i$. It has $|B_i|\ge1$ elements, and each of them is in conflict with $a_i$. So
\[
|N(a_i)\cup N(T_i)|\le\sum_{t\in T_i}|N(a_i)\cup N(t)|\le r|B_i|,\qquad\text{where }N(T_i)=\bigcup_{t\in T_i}N(t).
\]
Sum over $i$.\pmark

Suppose that the search stops with $\mathcal R\ne\emptyset$. The rows of $\mathcal S$ have $r|\mathcal R|+r|B|$ labels. In the vacant version all covering labels are those of Lemma~4.2, so
\begin{equation}\tag{4.1}
\text{at least } r|\mathcal R| \text{ labels in the rows of }\mathcal S\text{ are not covered, and hence not marked.}
\end{equation}
So \emph{the union condition implies that an independent transversal exists}: mark all labels. This is known in substance. Rabern \cite[Lemma~2.3]{Ra} assumes a bound on the degrees, but the proof uses it only through a bound of this kind on $|N(x)\cup N(y)|$. It even gives an independent transversal through any prescribed label.

\stitle{5}{Counting}

\subsection*{5.1\quad Random marks}

Let $k\ge1$ and mark every label independently with probability $1-e^{-k/r}\le k/r$. We call this a \emph{palette} of density $k$. For a palette, $m$ given labels are all unmarked with probability $e^{-km/r}$.

\stmt{LEMMA 5.1} Fix the graph and the set $X$ at the start of the search, before the palette is drawn. The roots may depend on the palette. The probability that the search can stop in a state in which at least $tr$ labels in the rows of $\mathcal S$ are not covered is at most $e^{-kt}k^{2n}(4e)^n$.\upr

\pf Describe such a state by the kind of every row and by the set $A$ of centers. A row is outside $\mathcal S$, or a root, or a row of $B$ with its original label, or a row of $B$ with a new, marked label. A root still has its original label, if any. So the state determines which labels are covered. The new labels and the centers are distinct, since no label of $X$ in $B$ is a center: each center is in conflict with a label of $X$.
They are covered and marked, and their number $q$ is at most $|B|+|A|\le2n$, because $|A|\le|B|$. At least $tr$ further labels are unmarked. So a given state occurs with probability at most $(k/r)^qe^{-kt}\le k^{2n}r^{-q}e^{-kt}$. The sum of $r^{-q}$ over all states is at most $(1+1+1+r\cdot\frac1r)^n(1+\frac1r)^{rn}\le(4e)^n$.\pmark

\subsection*{5.2\quad A count at the exact threshold}

\thm{5.2}{union_condition} Assume the union condition. Let $0<c\le1$ and $L=\log(1/c)$, and let $h$ be the number of rows that contain a label with more than $(1-c)r$ conflicts. Then the number of independent transversals is at least
\[
\Bigl(\frac{c\,r}{50\,(7+2L)}\Bigr)^{n-h}\Bigl(\frac{c\,r}{3000\,n\,(1+\log n+L)}\Bigr)^{h}.
\]
In particular, if every label has at most $(1-c)r$ conflicts, there are at least $\bigl(cr/(50(7+2L))\bigr)^n$ of them.\upr

For $c=\frac12$ and $h=0$ this is $(r/839)^n$. It covers rows of $r=2d$ labels with at most $d$ conflicts at each label. This is the exact threshold for existence, since rows of $2d-1$ labels need not have an independent transversal (see \cite{GHH}). We did not try to find good constants. If $c$ is fixed and $h\le\eta n/(1+\log n)$, the bound is still at least $(c'r)^n$ with $c'>0$ depending only on $c$ and $\eta$, since $(n(1+\log n))^{-h}\ge e^{-2\eta n}$. The cap concerns single labels only: the union of two neighbourhoods may have exactly $r$ labels.

\lead{Idea of the proof.} We construct a random independent transversal from several independent palettes. Labels from a sparse palette are cheap, and we show that the total cost is at most $2n$. A fixed transversal has such a small cost only with probability $(C/r)^n$. As the construction nearly always succeeds, there must be many transversals.

\pf Call the $h$ rows \emph{heavy} and the others \emph{light}.

\emph{The search with light roots.} Run the occupied search with roots that are light rows. If it stops, the labels of $X$ in the roots are in conflict with at most $(1-c)r|\mathcal R|$ labels. With Lemma~4.2, at least $cr|\mathcal R|$ labels in the rows of $\mathcal S$ are not covered. The other rows may be heavy, since Lemma~4.2 uses no degrees.

\emph{Start.} Take a palette $P_0$ of density $k_0=12n(1+\log n)$, and run the vacant search with all rows as roots. If it stops too early, at least $r$ labels are not covered, by (4.1). By Lemma~5.1 with $t=1$ this has probability at most
\begin{equation}\tag{5.1}
\exp\bigl(-k_0+2n\log k_0+(1+\log4)n\bigr)\le e^{-4.6n}\le0.011.
\end{equation}
Otherwise we have an independent transversal with all labels in $P_0$.

\emph{Stages.} Let $\delta_j=2^{-j}$, and let $J\ge1$ be the least integer with $\delta_Jn<1$. So $2^J\le2n$. Put
\[
z_j=4j+8+4L,\qquad k_j=\frac{z_j}{c\,\delta_j}.
\]
For $j=J,J-1,\dots,1$, in this order, take a new palette $P_j$ of density $k_j$. Let the roots be the light rows whose present label is not in $P_j$, and run the occupied search as long as there are at least $\delta_jn$ roots. A light row that is not a root has its label in $P_j$: at the start by the choice of the roots, and later because only marked labels are installed. If it stops too early, at least $c\,\delta_jn\,r$ labels are not covered. By Lemma~5.1 this has probability at most
\[
\exp\bigl(n(-z_j+2\log k_j+1+\log4)\bigr)\le e^{-(j+1)n}.
\]
The last inequality says $z_j\ge2\log z_j+2L+2j\log2+1+\log4+j+1$. For $j=1$ and $L=0$ it reads $12\ge10.75$, and the difference of the two sides grows with $j$ and with $L$. The start and all stages together fail with probability at most $0.011+\sum_{j\ge1}e^{-(j+1)}<\frac14$.

\emph{Cost.} Let $c(v)$ be the least $j\ge1$ with $v\in P_j$, and $c(v)=\infty$ if there is none. After stage $j$, fewer than $\delta_jn$ light rows have a label outside $P_j$, and later stages install only labels of cost less than $j$. So in the final transversal fewer than $\delta_jn$ light rows have a label of cost greater than $j$, for every $j\le J$. For $j=J$ there is none. The total cost of the light rows is therefore at most $n+\sum_{j\ge1}\delta_jn\le2n$.
The labels in the heavy rows lie in $P_0\cup\dots\cup P_J$.

\emph{Count.} Fix an independent transversal $F$. We bound the probability that the construction succeeds and gives $F$. For a label $v$,
\[
\mathbf E\,6^{-c(v)}\le\sum_{j\ge1}6^{-j}\,\frac{k_j}r=\frac1{cr}\sum_{j\ge1}3^{-j}(4j+8+4L)=\frac{7+2L}{cr}.
\]
A label lies in $P_0\cup\dots\cup P_J$ with probability at most $K/r$, where
\[
K=k_0+\sum_{j\le J}k_j\le12n(1+\log n)+\frac{4n\,z_J}c\le\frac{60\,n}c(1+\log n+L).
\]
The marks of different labels are independent. By Markov's inequality for the product of $6^{-c(v)}$ over the light rows,
\[
\PP(\text{the result is }F)\le6^{2n}\Bigl(\frac{7+2L}{cr}\Bigr)^{n-h}\Bigl(\frac Kr\Bigr)^h .
\]
The sum over all $F$ is at least $\frac34\ge0.72^n$, and $36/0.72=50$. This gives the theorem.\pmark

\subsection*{5.3\quad No cap}

The first step of the proof alone gives a bound without any cap. It has the right power of $r$, but it loses a factor of about $n\log n$ in every row.

\thm{5.3}{union_condition_no_cap} Under the union condition there are at least $0.98\,\bigl(r/(12n(1+\log n))\bigr)^n$ independent transversals.\upr
\pf By (5.1) the palette $P_0$ contains an independent transversal with probability at least $0.98$, and it contains a given one with probability at most $(k_0/r)^n$.\pmark

This says something only if $r$ is larger than about $12n\log n$. If we may leave a few rows empty, the loss disappears.

\thm{5.4}{union_condition_partial} Assume the union condition. Let $0<\varepsilon\le1$ and $k=\frac{12}\varepsilon\bigl(1+\log\frac1\varepsilon\bigr)\le r$. Then there are at least $0.98\,(r/k)^{(1-\varepsilon)n}$ sets of labels without conflicts that have at most one label in every row and miss at most $\varepsilon n$ rows.\upr
\pf Run the vacant search with a palette of density $k$. If it stops with more than $\varepsilon n$ roots, more than $\varepsilon nr$ labels are not covered. This has probability at most $\exp(-k\varepsilon n+2n\log k+(1+\log4)n)\le e^{-4.6n}$. So with probability at least $0.98$ the palette contains a set of the required kind. It contains a given one with probability at most $(k/r)^{(1-\varepsilon)n}$, since $k\le r$.\pmark

\subsection*{5.4\quad What follows from known tools}

Parts of Theorem~5.2 with $h=0$ can also be obtained by \emph{halving}, if the constant $c'$ need not be explicit. Keep a random half of every row, and repeat this until the length of the rows is bounded. By the Lov\'asz local lemma the conditions persist, with a small loss, in all rounds together with probability at least $e^{-n}$. Then use a theorem that gives one transversal in what is left. This works in two cases: if $|N(x)\cup N(y)|\le(1-\varepsilon)r$ for all conflicts, by Section~4; or if every label has at most $(1-c)r$ conflicts and at most $\lambda r$ of them in any single row, where $\lambda>0$ depends on $c$, by a theorem of Loh and Sudakov \cite[Theorem~1.1]{LS}. If the final length is $k$, a fixed transversal survives with probability $(k/r)^n$, so there must be at least $(c'r)^n$ of them.
Without slack, random fluctuations destroy the union condition. We did not find the remaining case in the literature: $c\le\frac12$, unions of up to $r$ labels, and many labels in conflict with a fixed fraction of another row.

\subsection*{5.5\quad Few heavy labels}

In Theorem~5.2 labels with many conflicts may occur in a few rows only. Now we let them occur in every row, but there must be few of them altogether. For example, let every row contain one label that is in conflict with $r-1$ labels of the next row, cyclically. Then every row is exempt in Theorem~5.2 unless $c\le\frac1r$, but there are only $n$ such labels, few enough for Theorem~5.5 if $r$ is at least about $\log n$.

\thm{5.5}{few_heavy, few_heavy_exponential} Assume the union condition. Let $0<c\le1$ and $L=\log(1/c)$. Call a label \emph{heavy} if it has more than $(1-c)r$ conflicts, and let there be at most $hr$ heavy labels. Then the number of independent transversals is at least
\[
\Bigl(\frac{c\,r}{50\,(7+2L)}\Bigr)^n\bigl(10^5\,n^2(1+\log n)\bigr)^{-(5h/(2c)+2)} .
\]
In particular, for fixed $c$ and $\eta$ there is a $c'>0$ such that there are at least $(c'r)^n$ of them if at most $\eta\,nr/(1+\log n)$ labels are heavy.\upr

\pf The second claim follows from the first, since the logarithm of the second factor is then $O(n)$. For the first let $h\le n$, as there are only $nr$ labels. The proof has the plan of Theorem~5.2. New is the start: an independent transversal in a sparse random set, with few heavy labels. For it we use Theorem~6.1, whose proof needs only Section~4.

\emph{Step 1: the start.} Let $k=15552\,n^2(1+\log n)$, and let the set $P_0$ contain every label with probability $\min(1,k/r)$, independently. We show: \emph{with probability at least $0.98$ there is an independent transversal in $P_0$ with at most $\frac32h+1$ heavy labels.}

Let first $k<r$, and put $\beta=1+\frac1{6n}$. With probability at least $0.98$ the set $P_0$ has the following properties.
\entry{(i)}{It has at most $\beta k$ labels in every row, and at most $\beta k$ labels in $N(x)\cup N(y)$ for all $x,y\in P_0$ in conflict.}
\entry{(ii)}{It has at most $(h+\frac1{12})k$ heavy labels, and at least $(n-\frac1{12})k$ labels in all.}
For (i) take a pair $x,y$ in conflict. Given that both are in $P_0$, the number of further labels of $P_0$ in $N(x)\cup N(y)$ has a mean of at most~$k$. As $\frac k{12n}\ge2$, it has to exceed $(1+\frac1{12n})k$ if (i) fails for the pair. By Chernoff's bound this has probability at most $\exp(-\frac k{432n^2})=e^{-36(1+\log n)}$. The mean number of pairs in conflict in $P_0$ is at most $\frac12(nr)^2(\frac kr)^2=\frac12n^2k^2\le2\cdot10^8n^8$. So we sum only over pairs in $P_0$, and the bound does not depend on~$r$. For a row the probability is smaller still. In (ii) the two deviations are $\frac k{12}$ from means of at most $nk$, and each has probability at most $e^{-52n}$. All these probabilities together are below~$0.02$.

If $k\ge r$, then $P_0$ contains all labels, and (i) and (ii) hold with $r$ in place of~$k$. We use this $k$ in the rest of Step~1.

Give every label of $P_0$ the weight $\frac1{\beta k}$. By (i) and Theorem~6.1 there is a random partial transversal $M$ in $P_0$ that contains every label of $P_0$ with exactly this probability. By (ii) it has at least $(n-\frac1{12})/\beta\ge n-\frac14$ labels in the mean, and at most $h+\frac1{12}$ heavy ones. Let a row without a label of $M$ cost $2(h+1)$, and a heavy label in $M$ cost~$1$. The mean cost is at most $\frac{h+1}2+h+\frac1{12}<\frac32h+1$. So some value of $M$ costs less than that. This is less than $2(h+1)$, so no row is missing.

\emph{Step 2: the stages.} Let $J\ge1$ be the integer with $6^{J-1}\le k<6^J$, now again with $k=15552\,n^2(1+\log n)$. Let $\delta_j$ and $k_j$ be as in the proof of Theorem~5.2. For $j=J,J-1,\dots,1$ take a new palette $P_j$ of density $k_j$, but \emph{mark only its light labels}, those that are not heavy. The roots are the rows whose present label is light and not in $P_j$. Run the occupied search as long as there are more than $\frac hc+\delta_jn$ roots.

Suppose that it stops too early. The root labels are light, so by Lemma~4.2 at least $cr|\mathcal R|$ labels in the rows of $\mathcal S$ are not covered. At most $hr$ of them are heavy. So at least $c\,\delta_jn\,r$ light labels are not covered, and they are not in $P_j$. The proof of Lemma~5.1 applies to light labels as it stands. The estimate in the proof of Theorem~5.2 shows that all stages together fail with probability at most $\sum_{j\ge1}e^{-(j+1)}<0.22$.

\emph{Cost.} For a label $v$ of $P_0\cup\dots\cup P_J$ let $c(v)$ be the least $j\ge1$ with $v\in P_j$, and $c(v)=J+1$ if $v$ is only in~$P_0$. Heavy labels are never installed. So after stage $j$ at most
\[
\tfrac32h+1+\tfrac hc+\delta_jn\ \le\ e_0+\delta_jn,\qquad e_0=\tfrac{5h}{2c}+1,
\]
rows have a label that is not in $P_j$. Later stages install only labels of cost less than~$j$. So in the final transversal at most $e_0+\delta_jn$ labels have a cost greater than $j$, for $1\le j\le J$, and its total cost is at most $n+\sum_{j=1}^J(e_0+\delta_jn)\le2n+e_0J$.

\emph{Step 3: the count.} Fix an independent transversal $F$. As in Theorem~5.2, and since $k<6^J$, a label satisfies
\[
\mathbf E\,\bigl[6^{-c(v)};\,v\in P_0\cup\dots\cup P_J\bigr]\ \le\ \frac{7+2L}{cr}+6^{-(J+1)}\,\frac kr\ \le\ \frac{7+2L}{cr}+\frac1{6r}\ \le\ \frac{43}{42}\cdot\frac{7+2L}{cr}.
\]
By Markov's inequality the result is $F$ with probability at most $6^{2n+e_0J}\bigl(\frac{43}{42}\cdot\frac{7+2L}{cr}\bigr)^n$. The sum over all $F$ is at least $\frac34$, since $0.02+0.22<\frac14$. Moreover $36\cdot\frac{43}{42}<37\le\frac34\cdot50$, and $6^J\le6k\le10^5n^2(1+\log n)$. This gives the theorem.\pmark

This leaves the case of more than about $nr/\log n$ labels with nearly $r$ conflicts, such as disjoint cliques, for which we have Theorem~2.1.

\subsection*{5.6\quad Random costs}

Let every label have a random cost, independent of the others and exponentially distributed with mean~$r$, and let $Z$ be the cost of the cheapest independent transversal, the sum of the costs of its labels. A bound for the mean of $Z$ gives a count: \emph{if $\mathbf E\,Z\le Cn$, there are at least $\frac12\bigl(r/(2eC)\bigr)^n$ independent transversals.} Indeed, with probability at least $\frac12$ one of them costs at most $2Cn$, and a given one does so with probability at most $\frac1{n!}\bigl(\frac{2Cn}r\bigr)^n\le\bigl(\frac{2eC}r\bigr)^n$.

\stmt[clay]{THEOREM 5.6} \emph{Let the labels be divided into pieces of at most $r$ labels, each spread over the rows in any way, such that conflicts occur only inside pieces. Then $\mathbf E\,Z\le2n-1$.}\flushend{\footnotesize\color{muted}[\textcolor{clay}{\sffamily written proof, not formalized}]}

\pf Let any two labels of a piece in different rows be in conflict. Let $c_v$ be the costs, and let $Z'$ be the minimum of $\sum_vc_vx_v$ over all $x\ge0$ with sum $1$ in every row and sum at most $1$ in every piece. Such $x$ exist, for instance $x_v=\frac1r$. The constraints are those of a transport problem, so the minimum is attained at a vector of zeros and ones, that is, at an independent transversal. So $Z=Z'$. By duality $Z'$ is the maximum of $\sum_iy_i-\sum_Qz_Q$ over real $y_i$ for the rows and $z_Q\ge0$ for the pieces with
\[
l_v:=y_{i(v)}-z_{Q(v)}\le c_v\quad\text{for every label }v .
\]
The optimal pairs $(y,z)$ form a closed convex set; take the one of least Euclidean norm. Let $S$ be the set of labels with $l_v=c_v$, and $u_v=\max(l_v,0)$.

\emph{Step 1.} $\sum_vu_v\ge\sum_vl_v\ge r\sum_iy_i-r\sum_Qz_Q=rZ'$, since a row has $r$ labels and a piece at most~$r$.

\emph{Step 2: the choice depends only on $S$ and the costs on $S$.} Change the costs outside $S$ to any positive $c'_v>l_v$. An optimal $x$ is $0$ outside $S$, by complementary slackness. So $x$ and $(y,z)$ have the same value for the new costs, and both stay optimal. If another optimal pair for the new costs had smaller norm, a small step from $(y,z)$ towards it would lead to an optimal pair for the old costs with smaller norm. So $(y,z)$ and $S$ do not change. Hence, given $S$ and the costs on~$S$, the other costs are independent exponential variables under the conditions $c_v>u_v$. Their means are $u_v+r$.

\emph{Step 3.} As $u=c$ on $S$, the mean of the sum of all $nr$ costs is
\[
r\cdot nr=\mathbf E\sum_vu_v+r\,\mathbf E\,(nr-|S|),\qquad\text{so}\quad\mathbf E\sum_vu_v=r\,\mathbf E|S| .
\]
With Step~1, $\mathbf E\,Z'\le\mathbf E|S|$.

\emph{Step 4: $|S|\le2n-1$ with probability~$1$.} If $z_Q>0$, an optimal $x$ has sum $1$ in~$Q$. As the sum of all $x_v$ is $n$, there are at most $n$ such pieces. There are not exactly $n$: otherwise lower all $y_i$ and these $z_Q$ by the same small amount. The pair stays feasible with the same value, so it stays optimal, and its norm falls, since $\sum_iy_i\ge Z\ge0$ and the $z_Q$ are positive. This contradicts the choice of $(y,z)$. On $S$ the costs are $c_v=y_{i(v)}-z_{Q(v)}$, so they are a linear image of at most $2n-1$ numbers. If $|S|\ge2n$, the costs on $S$ lie in a proper subspace that depends only on $S$ and on the set of the $Q$ with $z_Q>0$. There are finitely many such subspaces, and each has probability~$0$.\pmark

The idea that random costs make the value of a linear program small, by way of the size of a basis, is that of Dyer, Frieze and McDiarmid~\cite{DFM}. For $r=n$ and $n$ classes $Z$ is the value of the random assignment problem, whose mean is $(\zeta(2)+o(1))\,n$ by a theorem of Aldous~\cite{Al}.

\stitle{6}{Prescribed probabilities}

If every label has at most $r/2$ conflicts, some random independent transversal is uniform in every row. This is a theorem of Aharoni, Berger and Ziv (\cite{ABZ}, Theorem~5.7 of the preprint). We extend it to the union condition, with weights and with rows of any sizes. A \emph{partial transversal} is a set of labels without conflicts that has at most one label in every row. For a function $p$ on the labels write $p(A)=\sum_{v\in A}p(v)$. We first state what we need from Section~4.

\lead{Search lemma.} \emph{Let $\mathcal R$ be a set of rows, and let $W$ be a set of labels that meets every row of $\mathcal R$ but contains no independent transversal of $\mathcal R$. Let $Z\subseteq W$ be a partial transversal with labels in rows of $\mathcal R$ only. Then there are a partial transversal $X\subseteq W$ with a label in every row that $Z$ meets, a nonempty set $Y\subseteq X$ and, for every $y\in Y$, a label $a(y)\in W$ in a row of $\mathcal R$ and in conflict with $y$, such that every label of $W$ in the rows of $Y$ is in conflict with some $y\in Y$ or some $a(y)$.}

\pf Take only the rows of $\mathcal R$, mark the labels of $W$, and run the vacant search from $X=Z$, with the rows that $Z$ does not meet as roots. Rows that are not roots keep a label of $X$, and $X\subseteq W$. By Lemma~4.1, which needs neither the union condition nor equal rows, the search stops. A root remains, since $W$ contains no independent transversal of $\mathcal R$, and all labels of $W$ in the rows of $\mathcal S$ are covered. Let $Y$ be the set of labels of $X$ in the rows of $B$, and let $a(y)=a_i$ for $y$ in a row of $B_i$. A root contains a covered label of $W$, so there is a center, and $Y\ne\emptyset$.\pmark

\thm{6.1}{prescribed_partial, uniform} Let $p\ge0$ be weights on the labels with sum at most $1$ in every row, and let $p(N(x)\cup N(y))\le1$ for all $x,y$ in conflict with $p(x),p(y)>0$. Then there is a random partial transversal that contains every label $v$ with probability exactly $p(v)$. If all rows have sum $1$, it is an independent transversal. In particular, under the union condition there is a random independent transversal that is uniform in every row.\upr

\pf A row is used with probability the sum of its weights, and for the last sentence we take $p=1/r$. So only the first needs a proof.

\emph{Step 1. The nearest point.} Among all random partial transversals take one, $S$, for which the probabilities $q(v)=\mathbf P(v\in S)$ minimise $\sum_v(p(v)-q(v))^2$. It exists by compactness. Let $w=p-q$ and suppose that $w\ne0$. Let $\mathcal O$ be the set of partial transversals $M$ for which $w(M)$ is largest.

\emph{Every value of $S$ with positive probability is in $\mathcal O$.} For replace $S$ by a fixed $T$ with probability $s$. Then $q$ changes by $s(\mathbf 1_T-q)$ and the sum of squares by $-2s\bigl(w(T)-\sum_vq(v)w(v)\bigr)+O(s^2)$. So $w(T)\le\sum_vq(v)w(v)$, and the right side is the mean of $w(S)$.

\emph{We have $w\ge0$.} If $q(v)=0$, then $w(v)=p(v)\ge0$. Otherwise $v$ lies in some $M\in\mathcal O$, and $M$ without $v$ is not heavier.

\emph{Let $c\ge0$ be a function on the labels with $c(M)\ge k$ for all $M\in\mathcal O$. Then}
\begin{equation}\tag{$\dagger$}
\sum_vp(v)c(v)\ \ge\ k+\sum_vw(v)c(v),
\end{equation}
because $p=q+w$, and $\sum_vq(v)c(v)$ is the mean of $c(S)$.

\emph{Step 2. The search.} Let $\mathcal R$ be the set of rows that contain a label with $w>0$, and let $W$ be the set of labels with $w>0$ at which $w$ is largest in their row. If $W$ contains an independent transversal of $\mathcal R$, then every $M\in\mathcal O$ meets every row of $\mathcal R$. For $c=1$ on one such row, $c=0$ elsewhere and $k=1$, ($\dagger$) then says that $p$ has sum more than $1$ in this row, a contradiction. So the search lemma applies, with $Z=\emptyset$, and gives $Y\subseteq W$ and the labels $a(y)$.

\emph{Step 3. The function $c$.} Let $W_0$ be the set of labels of $W$ in the rows of $Y$ that are in conflict with no label of $Y$. It contains $Y$. Let $c=1$ on $W_0$ and $c(v)=|N(v)\cap Y|$ for all other labels. For every label $a$ among the $a(y)$ single out one $t_a\in Y$ with $a(t_a)=a$. Every label of $W_0$ is in conflict with some $a$ and not with $t_a$. Hence
\[
\sum_vp(v)c(v)=\sum_{y\in Y}p(N(y))+p(W_0)\le\sum_{y\in Y}p(N(y))+\sum_ap\bigl(N(a)\setminus N(t_a)\bigr)\le|Y|,
\]
because $p(N(t_a)\cup N(a))\le1$, and $p(N(y))\le1$ for the other $y\in Y$. Here we used $p\ge w>0$ on~$W$.

\emph{Step 4. Exchange.} We show $c(M)\ge|Y|$ for all $M\in\mathcal O$. Suppose that some $y\in Y\setminus M$ is in conflict with no label of $M$. Put $y$ into $M$, in place of the label $v$ of $M$ in its row. As $w(y)>0$ is the largest value in the row and $w(M)$ is largest, $v$ exists and lies in $W$, and the new set is in $\mathcal O$. Since $c(v)\ge1=c(y)$, the value $c(M)$ does not increase. And $|M\cap Y|$ grows, because $v\notin Y$. So the exchanges come to an end. Then every $y\in Y\setminus M$ is in conflict with a label of $M$, and the labels of $M\cap Y$ lie in $W_0$. So $c(M)\ge|Y\setminus M|+|Y\cap M|=|Y|$, and this held at the start too.

Now ($\dagger$) with $k=|Y|$ gives $\sum_vp(v)c(v)>|Y|$, since $w>0$ and $c=1$ on $Y\ne\emptyset$. This contradicts Step~3.\pmark

The proof gives no efficient construction. For equal weights, a longer induction as in \cite{ABZ} is constructive; it is in the folder of the programs (Appendix~A).

If $p(N(x))\le\frac12$ for all $x$, the weighted form is again due to Aharoni, Berger and Ziv (\cite{ABZ}, Theorem~4.1 of the preprint; see \cite[Theorem~21]{GHH}, where it is cited as Theorem~10). Su \cite{Su1,Su2} also prescribes the probabilities of the labels, and bounds the probability of every single transversal from below. Su's theorems assume a bound with fixed slack on the conflicts at one label or at two labels in conflict, and that single labels, or the conflicts of a label in one row, have small weight. So they do not cover the union condition.

\lead{Rows of different sizes.} Now let the rows $V_1,\dots,V_n$ be nonempty and of any sizes, and assume
\begin{equation}\tag{6.1}
|N(x)\cup N(y)|\le\min(|V_i|,|V_j|)\qquad\text{for all }x\in V_i,\ y\in V_j\text{ in conflict.}
\end{equation}

\thm{6.2}{half, avoiding} Assume (6.1).

(a) There is a random partial transversal that contains every label $v$ with probability exactly $1/(2|V_i|)$, where $V_i$ is the row of $v$.

(b) Let $C$ be a set of labels with $\sum_i|C\cap V_i|/|V_i|<1$. Then some independent transversal contains no label of $C$.\upr

\pf Let $p(v)=1/|V_i|$ for $v\in V_i$. (a) If $u\in N(x)$ lies in $V_j$, then $|N(x)|\le|V_j|$ by (6.1), so $p(u)\le1/|N(x)|$. Hence $p(N(x))\le1$ for all $x$, and Theorem~6.1 applies to $p/2$.

(b) For a graph $H$ let $\eta(H)$ be the connectivity of its independence complex plus~$2$. It is $0$ if $H$ is empty and $\infty$ if $H$ has an isolated vertex. We use two theorems, both quoted from \cite[Theorems~7 and~13]{HW}. The topological Hall theorem says that there is an independent transversal if for every set $J$ of rows the graph on their labels has $\eta\ge|J|$. Meshulam's theorem says that $\eta(H)\ge\min\{\eta(H-e),\eta(H')+1\}$ for every edge $e=xy$, where $H'$ is $H$ without $N(x)\cup N(y)$. Remove the conflicts one by one, in the order of the smaller of their two row sizes, smallest first.
When $xy$ is removed, let $m$ be this size. All labels that still have conflicts then lie in rows of size at least~$m$. So the present set $N(x)\cup N(y)$, which has at most $m$ labels, has $p(N(x)\cup N(y))\le1$. By induction on the number of conflicts, for all sets $Z$ of labels at once, the graph on $Z$ has $\eta\ge p(Z)$. Apply this to the labels outside $C$ in the rows of $J$. There $p(Z)>|J|-1$, so $\eta\ge|J|$, since $\eta$ is an integer or~$\infty$.\pmark

\thm{6.3}{small_rows} Assume (6.1). Let $b$ be the largest row size, and let every label in a row of fewer than $b$ labels have at most one conflict. Then there is a random independent transversal that is uniform in every row.\upr

\stmt{COROLLARY 6.4} \emph{Let $k\in\{1,2\}$, and let every label of $V_i$ have at most $\min(k,|V_i|-k)$ conflicts, for every $i$. Then there is a random independent transversal that is uniform in every row.}\leanend{few_conflicts}

King \cite[version~1, Theorem~5]{Ki} announced this for all $k$, but withdrew it because of an error.

\emph{Proof of the corollary.} If $|V_i|>2k$, replace $V_i$ by a random set of $2k$ of its labels. This keeps the hypothesis, and uniform choices from the random sets are uniform in $V_i$. Rows of $k$ labels have no conflicts, and we can choose from them separately. The other rows have $k+1$ to $2k$ labels, so for $k\le2$ at most the sizes $k+1$ and $2k$ occur. In rows of $k+1$ labels every label has at most one conflict. If $|V_i|\le|V_j|$, then $|N(x)|+|N(y)|\le|V_i|-k+k$, which gives (6.1).\pmark

\emph{Proof of Theorem 6.3.} Rows with one label have no conflicts by (6.1); drop them. Let $p(v)=1/|V_i|$ for $v\in V_i$, suppose that the theorem fails, and take $w$, $\mathcal O$, $\mathcal R$ and $W$ from Steps 1 and~2 of the proof of Theorem~6.1. They use only that $p$ has sum at most $1$ in every row. Let $V^+$ be the set of labels with $w>0$. For a partial transversal $Y\subseteq W$, $Y\ne\emptyset$, define $W_0$ and $c$ as in Step~3, but with $c=0$ outside $V^+$. If $M\in\mathcal O$, then $M\cap V^+$ is also in $\mathcal O$ and has the same value of~$c$. Step~4 for sets $M\subseteq V^+$ stays inside $V^+$. So again $c(M)\ge|Y|$ on $\mathcal O$, and by ($\dagger$) it is enough to find such a $Y$ with $\sum_vp(v)c(v)\le|Y|$.

\emph{Search.} Call rows of fewer than $b$ labels small. If $W$ contains no independent transversal of the small rows in $\mathcal R$, apply the search lemma to these rows in place of~$\mathcal R$, with $Z=\emptyset$. All $y$ and $a(y)$ then lie in small rows, so $N(y)\cup N(a(y))=\{a(y),y\}$ has weight at most~$1$, and the $Y$ of the lemma satisfies the inequality as in Step~3. Otherwise apply the lemma to $\mathcal R$, and let $Z$ be such a transversal. Let $Y_0\subseteq X$ be the set $Y$ that it gives.

\emph{Closure.} Start with $Y=Y_0$. As long as a small row that contains no label of $Y$ has a label of $V^+$ in conflict with $Y$, add the label of $X$ in this row to $Y$. At the end $Y\subseteq X$ is a partial transversal.

\emph{Count.} Let $c_s$ be the sum of $c$ over the labels in rows of at most $s$ labels, and $n_s$ the sum of the sizes of those rows of $Y$ that have at most $s$ labels. We show $c_s\le n_s$ for all $s\le b$. Let $s=b$. For $y\in Y_0$ we have $|N(y)\cup N(a(y))|\le n(y)$, the size of the row of $y$, by (6.1). A label of $W_0$ in the rows of $Y_0$ is in conflict with some $a(y)$, $y\in Y_0$, and not with $Y$. As in Step~3 of Theorem~6.1, the sums $|N(y)|$ for $y\in Y_0$ and these labels together contribute at most $\sum_{y\in Y_0}n(y)$ to $c_b$. A label $y$ added later has at most one conflict, and its row contains a label in conflict with $Y$, hence at most $n(y)-1$ labels of $W_0$. Together this is at most $n(y)$. Now let $s<b$. Labels in small rows have at most one conflict, so $c\le1$ there. By the closure, $c=0$ in small rows without a label of~$Y$. So $c_s\le n_s$. Finally, a label in a row of $m$ labels has weight $\frac1m=\frac1b+\sum_{m\le s<b}\bigl(\frac1s-\frac1{s+1}\bigr)$. Hence
\[
\sum_vp(v)c(v)=\frac{c_b}b+\sum_{s<b}\Bigl(\frac1s-\frac1{s+1}\Bigr)c_s\le\frac{n_b}b+\sum_{s<b}\Bigl(\frac1s-\frac1{s+1}\Bigr)n_s=|Y|.\tag*{\textcolor{jade}{$\blacksquare$}}
\]

\stitle{7}{Entropy}

Independent choices with probabilities $q$ avoid all conflicts with probability at least $n!/n^n$ if there is a random independent transversal whose law $\mu$ has relative entropy $D(\mu\,\|\,q)\le\log(n^n/n!)$. Indeed, the relative entropy of a law on an event of probability $p$ is at least $\log(1/p)$. Can $\mu$ also choose every label $v$ with probability $q(v)$ (Question~9.5)? We prove two cases.

\lead{Splitting one measure into rows.} Let a label occur in several rows and be in conflict with its own copies. Then the conjecture reads as follows. Let $q$ be weights of total $n$ on the vertices of a graph and $N[x]=N(x)\cup\{x\}$. Let $q(N[x]\cup N[y])\le1$ for $x,y$ in conflict and $q(N[x])\le1$ for all $x$. However we write $q=q_1+\dots+q_n$ with rows $q_i$ of weight $1$, independent choices from the rows have no conflict with probability at least $n!/n^n$. This is equivalent: copies of $x$ and $y$ in two rows block only copies of members of $N[x]\cup N[y]$, and conversely every label can be a vertex of its own.

If all rows are equal, $q_i=q/n$, this is true, and $q(N[x])\le1$ is enough: choose the labels one after the other; each blocks at most the share $\frac1n$ of every row, so the probability is at least $\prod_{j<n}(1-\frac jn)=n!/n^n$. We extend this greedy bound to all weights $w\ge0$. Let $i_n(w)$ be the sum of $\prod_{x\in S}w(x)$ over the independent sets $S$ of size $n$.

\thm{7.1}{capacity, entropy} (Capacity form of the greedy bound.) Let $q\ge0$ be weights on the vertices of a finite graph with integer total $n$, and let $q(N[x])\le1$ for all $x$. Then for all $w\ge0$
\[
i_n(w)\ \ge\ \prod_x\Bigl(\frac{w(x)}{q(x)}\Bigr)^{q(x)} .
\]
Equivalently, there is a random independent set of $n$ vertices that contains every $x$ with probability $q(x)$ and has entropy at least $\sum_xq(x)\log\frac1{q(x)}$. Here a factor with $q(x)=0$ is $1$, and $0\log\frac10=0$.\upr

If we distribute the $n$ vertices of the random set over the $n$ rows at random, every row has the law $q/n$, and the relative entropy is at most $\log(n^n/n!)$. So this is the entropy form for equal rows.

\pf Where $q(x)=0$ we may put $w(x)=0$; this only makes $i_n(w)$ smaller. If $w(x)=0<q(x)$ for some $x$, the right side is $0$. So let $w=qu$ with $u>0$, and write $u^q=\prod_xu(x)^{q(x)}$. We prove $i_n(qu)\ge u^q$ for all $u>0$ by induction on $n$. The case $n=0$ is clear.

\emph{Step 1: a minimum.} Let $n\ge1$, let $u_0>0$ be given, and let $a$ be its smallest value. On the compact set of all $u$ with $a\le u\le u_0$ the quotient $i_n(qu)/u^q$ has a minimum. It is enough to prove the claim for a $u$ where it is attained. Choose a random independent set $S$ of $n$ vertices with probability proportional to $\prod_{y\in S}q(y)u(y)$. Among the vertices with $q>0$ let $u$ have the largest value $b$. We claim that some $x$ with $q(x)>0$ and $u(x)=b$ satisfies $\mathbf P(x\in S)\le q(x)$.
If $b>a$, every such $x$ does. For $u(x)$ can be lowered a little, and the derivative of the logarithm of the quotient with respect to $\log u(x)$ is $\mathbf P(x\in S)-q(x)$, so this is at most $0$ at the minimum. If $b=a$, then $u=a$ at all vertices with $q>0$. The probabilities $\mathbf P(x\in S)$ are $0$ where $q=0$, and they add up to $n=\sum_xq(x)$. So $\mathbf P(x\in S)\le q(x)$ for one of these vertices.

\emph{Step 2: one vertex less.} For this $x$ let $v$ be $qu$ outside $N[x]$ and $0$ on $N[x]$. The sets that contain $x$ contribute $q(x)u(x)\,i_{n-1}(v)$ to $i_n(qu)$, so $\mathbf P(x\in S)\le q(x)$ gives
\[
u(x)\,i_{n-1}(v)\ \le\ i_n(qu).
\]
If $i_n(qu)=0$, there is no random set $S$, but then this holds for every $x$ with $q(x)>0$, and we take one with $u(x)=b$. The weight $q$ outside $N[x]$ is at least $n-1$. So there are weights $q'\le q$ of total $n-1$ that vanish on $N[x]$, for example a multiple of $q$ outside $N[x]$. They satisfy the hypothesis, since $q'\le q$. By induction $i_{n-1}(v)\ge i_{n-1}(q'u)\ge u^{q'}$. The weights $q-q'\ge0$ have total $1$, and $u\le u(x)$ wherever they are positive, so $u^{q-q'}\le u(x)$. Together $i_n(qu)\ge u(x)\,u^{q'}\ge u^q$.

\emph{Step 3: the random set.} Let $H=\sum_xq(x)\log\frac1{q(x)}$. For $\varepsilon>0$ minimise $\log i_n(e^h)-\sum_xq(x)h(x)+\varepsilon\sum_xh(x)^2$ over~$h$. By the first form, with $w=e^h$, the first two terms together are at least $H$, and the last tends to infinity with $h$. So a minimum exists. There the law with probabilities proportional to $\prod_{x\in S}e^{h(x)}$ contains $x$ with probability $q(x)-2\varepsilon h(x)$, and its entropy is $\log i_n(e^h)-\sum_xq(x)h(x)+2\varepsilon\sum_xh(x)^2\ge H$. Comparison with $h=0$ gives $\varepsilon\sum_xh(x)^2\le\log i_n(1)-H$, so $\varepsilon h\to0$ for $\varepsilon\to0$. A limit of these laws contains every $x$ with probability $q(x)$ and has entropy at least~$H$. Conversely, for a law $\mu$ as in the second form, $\log i_n(w)$ is at least the entropy of $\mu$ plus $\sum_xq(x)\log w(x)$, by Jensen's inequality. This is the first form again.\pmark

\thm{7.2}{two_rows} Let two rows satisfy the union condition with weights $q>0$. Then there is a random independent transversal that contains every label $v$ with probability $q(v)$ and whose density $\rho$ with respect to independent choices satisfies $\mathbf E\rho^2\le2$. In particular $D(\mu\,\|\,q)\le\log2$.\upr

Two cliques with weight $\frac12$ in each row show that $\log2$ is best possible. The last claim is Jensen's inequality, $D(\mu\,\|\,q)=\mathbf E\rho\log\rho\le\log\mathbf E\rho^2$.

\pf Let $m(x)=q(N(x))$ and $(Th)(x)=\sum_{y\in N(x)}q(y)h(y)$ for functions $h$ on the labels of both rows, with $\langle f,h\rangle=\sum_xq(x)f(x)h(x)$. For $x,y$ in conflict $m(x)+m(y)\le1$. With $\theta=(1-m(x))/m(x)$ we have $1/\theta\le(1-m(y))/m(y)$, so $2|h(x)h(y)|\le\theta h(x)^2+h(y)^2/\theta$ gives, summed over the conflicts,
\begin{equation}\tag{7.1}
|\langle h,Th\rangle|\le\sum_xq(x)\bigl(1-m(x)\bigr)h(x)^2 .
\end{equation}

Let $0<\varepsilon<1$ and $Zh=h-(1-\varepsilon)(mh+Th)$. By (7.1), $\langle h,Zh\rangle\ge\varepsilon\langle h,h\rangle$. So $Z$ is positive definite. Its entries off the diagonal are not positive, so all entries of its inverse are nonnegative. Let $Zz=1$; then $z\ge0$. Let $J$ be $1$ on the first row and $-1$ on the second. Then $TJ=-mJ$, so $ZJ=J$ and $\langle J,z\rangle=\langle ZJ,z\rangle=\langle J,1\rangle=0$. Hence $z$ has the same sum $\zeta$, weighted by $q$, over both rows. For $x$ in the first and $y$ in the second row put
\[
r(x,y)=\frac{z(x)+z(y)}{1+\zeta},\qquad\rho_\varepsilon(x,y)=\begin{cases}\varepsilon\,r(x,y)&\text{if }x,y\text{ are in conflict,}\\ r(x,y)&\text{otherwise.}\end{cases}
\]
Then $\sum_yq(y)\rho_\varepsilon(x,y)=\bigl((Zz)(x)+\zeta\bigr)/(1+\zeta)=1$, and in the same way for $y$. So $\rho_\varepsilon$ is the density of a law that chooses every $v$ with probability $q(v)$, and
$\mathbf E\rho_\varepsilon^2\le\mathbf E\rho_\varepsilon r=2\zeta/(1+\zeta)<2$. Let $C$ be the event of a conflict. Then $\varepsilon\,\mathbf E\mathbf 1_Cr^2\le\mathbf E\rho_\varepsilon r\le2$, so the law gives $C$ probability $\varepsilon\,\mathbf E\mathbf 1_Cr\le\sqrt{2\varepsilon}$. A limit for $\varepsilon\to0$ has all the properties.\pmark

Neither proof covers three different rows: the first averages over the rows, and the second uses that no entry of $Z$ off the diagonal is positive.

\lead{Claw-free components.} In the splitting form, Theorem~7.1 and the proof of Theorem~2.1 have a common extension. A graph is \emph{claw-free} if no vertex has three neighbours without edges between them.

\thm{7.3}{claw_free} Let $G$ be a graph with claw-free components $G_1,\dots,G_k$, and let $\nu_j$ be a probability distribution on the vertices of $G_j$. Choose $n$ vertices independently: the $i$-th lies in $G_j$ with probability $a_{ij}$ and then has the distribution $\nu_j$. For every vertex $v$ let the expected number of chosen vertices in $N[v]$ be at most~$1$. Then with probability at least $n!/n^n$ the $n$ vertices are different and no two are adjacent.\upr

\pf Let $q_i(v)=a_{ij}\nu_j(v)$ for $v\in G_j$, $q=\sum_iq_i$ and $L_v(x)=\sum_iq_i(v)x_i$, and let $Q$ be the sum of $\prod_{v\in S}L_v$ over the independent sets $S$ of $n$ vertices. The probability in question is the coefficient of $x_1\cdots x_n$ in $Q$. By Theorem~7.1 and the inequality of the means,
\[
Q(x)\ \ge\prod_{v:\,q(v)>0}\Bigl(\sum_i\frac{q_i(v)}{q(v)}\,x_i\Bigr)^{q(v)}\ge\ \prod_v\prod_ix_i^{q_i(v)}=x_1\cdots x_n\qquad(x>0).
\]
It remains to pass from this bound to the coefficient. Let $i_k(j)$ be the sum of $\prod_{v\in S}\nu_j(v)$ over the independent sets $S$ of $G_j$ with $k$ vertices, and $c_j(k)=k!\,i_k(j)$. All zeros of $\sum_ki_k(j)z^k$ are real, by a theorem of Chudnovsky and Seymour, which Engstr\"om \cite[Theorem~2.5]{En} extended to weights (another proof is in \cite[Theorem~3.5]{LR}). So Newton's inequalities show that the sequence $c_j$ is log-concave. It has no internal zeros, since subsets of independent sets are independent.

With $z_j=\sum_ia_{ij}x_i$ and $c(\alpha)=\prod_jc_j(\alpha_j)$ we have $Q=\sum_{|\alpha|=n}c(\alpha)\prod_jz_j^{\alpha_j}/\alpha_j!$. Let $|\alpha|=|\beta|=n$ and $\alpha_i>\beta_i$. Then $\alpha_j<\beta_j$ for some~$j$, and since $c_i$ and $c_j$ are log-concave, $c(\alpha)\,c(\beta)\le c(\alpha-e_i+e_j)\,c(\beta+e_i-e_j)$, where $e_i$ is the $i$-th unit vector. This means that $\log c$ is M-concave. By Br\"and\'en and Huh \cite[Corollary~3.16 and Theorem~2.10]{BH} $Q$ is then a Lorentzian polynomial, first in $z$ and so also in~$x$, and these are the strongly log-concave homogeneous polynomials \cite[Theorem~2.30]{BH}. For them Gurvits \cite[Theorem~3.5(2)]{GuL} proved that the coefficient of $x_1\cdots x_n$ is at least $n!/n^n$ times the infimum of $Q(x)/(x_1\cdots x_n)$ over $x>0$. This infimum is at least~$1$.\pmark

The proof uses that the components are claw-free only for the log-concavity of $k!\,i_k(j)$. So the theorem holds for all graphs and distributions $\nu_j$ with this property.

For complete components this is Theorem~2.1, and for one component it is the case of equal rows for claw-free graphs. By the hexagon in Section~2 it fails if the distributions inside a component may differ.

\lead{Related results.} We found no earlier statement of Theorems~7.1 to~7.3. Lee and Seo \cite[Theorem~1.1]{LeS} bound the weighted number of independent sets of all sizes from below by the degrees, with a separate weight for every vertex; Theorem~7.1 is of this kind for sets of one size. Theorem~7.3 with the weaker bound $e^{-n}$ follows from published results: replace every vertex by a clique, and combine the bound of Lee and Seo with \cite[Theorem~2.5]{En} and Gurvits's theorem on strongly log-concave functions \cite[Theorem~3.5]{GuL}.

\stitle{8}{Rows without a conflict}

Let every row choose a label as in Section~1, with weights of sum $1$, and let $u$ be the number of rows whose label is in conflict with no other chosen label. Conjecture~1.1 bounds the probability of $u=n$. For $n$ equal classes the mean number of sets of $k$ such rows is
\[
\mathbf E\binom uk=\binom nk\,\pi_k,\qquad \pi_k=\frac{n(n-1)\cdots(n-k+1)\,(n-k)^{n-k}}{n^n}\qquad(0^0=1).\tag{8.1}
\]
Is this the least value under the union condition? For $k=n$ this is Conjecture~1.1. So it is for $k=n-1$: a conflict spoils two rows, so $u=n-1$ is impossible, and $\pi_{n-1}=\pi_n$. By Theorem~1.2 the answer is yes in these two cases if $n\le5$. We prove it for $k=1$ and every $n$. If the labels fall into $n$ classes of weight~$1$, it is true for all $k\le n$ by known results on permanents:

\thm{8.1}{private_set, private_rows} Let row $i$ choose the colour $v$ with probability $a_{iv}$, independently of the other rows. If $C$ is a set of $k\le n$ colours with $\sum_ia_{iv}=1$ for every $v\in C$, then every colour of $C$ is chosen by exactly one row with probability at least $\pi_k$. So if $(a_{iv})$ is a doubly stochastic $n\times n$ matrix and $u$ is the number of rows whose colour no other row has, then $\mathbf E\binom uk\ge\binom nk\pi_k$ for every $k\le n$.\upr

\pf Let $r_i=1-\sum_{v\in C}a_{iv}$ be the probability that row $i$ chooses outside $C$. Let $B$ be the $n\times n$ matrix with the $k$ columns of $C$ and $n-k$ columns equal to $\frac1{n-k}(r_i)_i$. Its rows have sum $1$. So do its columns, because $\sum_ir_i=n-k$. For $k=n$ all $r_i$ are $0$, and no column is added. In the permanent of $B$ the columns of $C$ select the rows that choose these colours, and the other $n-k$ rows can be matched with the equal columns in $(n-k)!$ ways. Hence the probability in question is
\[
\frac{(n-k)^{n-k}}{(n-k)!}\,\operatorname{per}B\ \ge\ \frac{(n-k)^{n-k}}{(n-k)!}\cdot\frac{n!}{n^n}=\pi_k
\]
by van der Waerden's bound. For the second claim sum over all sets $C$ of $k$ colours: $\binom uk$ is the number of sets of $k$ colours that are each chosen exactly once.\pmark

For $k\ge1$ the first bound is attained if and only if $a_{iv}=\frac1n$ for all $i$ and all $v\in C$. Indeed, in van der Waerden's bound equality holds only if all entries of $B$ are $\frac1n$; and if the columns of $C$ are of this kind, then $r_i=\frac{n-k}n$, so all entries of $B$ are $\frac1n$. So for a doubly stochastic matrix and $1\le k\le n$ equality holds in the second claim, too, only if all entries are $\frac1n$. Lean has all this (\lean{private_set_eq_iff}, \lean{private_rows_eq_iff}). The case of equality in van der Waerden's bound was in Lean before, in \href{https://github.com/mo271/FormalBook}{FormalBook}, a formalization of \emph{Proofs from THE BOOK} (Chapter~24); our Lean proof (\lean{van_der_waerden_eq_iff}) adapts it.

\lead{Sources.} For $k=n$ Theorem~8.1 is van der Waerden's bound. For $k=1$ it is a case of a theorem of Hoeffding \cite[Theorem 5]{Ho}, with the case of equality. For doubly stochastic matrices all cases are contained in Gurvits's proof of van der Waerden's bound: differentiate $\prod_i\sum_va_{iv}x_v$ once in each $x_v$ with $v\in C$ and put these variables equal to~$0$. The probability in question is the value of the result where all other variables are~$1$, and $k$ steps of \cite[(14)]{LaS} bound it by~$\pi_k$; see also \cite[Theorem 4.10]{GuS}. We found no earlier form of Theorem~8.2 for the union condition.

If the classes have weight less than $1$, the columns of $B$ no longer have sum $1$, and our proof of Theorem~8.1 stops.

\thm{8.2}{clear_rows_le, clear_rows_eq_iff} Under the union condition $\mathbf E\,u\ge n\bigl(1-\frac1n\bigr)^{n-1}$ for every $n\ge2$. For $n\ge3$ equality holds if and only if the labels fall into $n$ classes, each with weight $\frac1n$ in every row, and two labels of different rows are in conflict exactly if they are in the same class.\upr

\pf We use the notation of Section~3.3; all labels have positive weight. The label $x$ meets no conflict with probability $\psi(x)=\prod_i(1-m_i(x))$, and $\mathbf E\,u=\langle\psi\rangle$.

Let $x\sim y$ with $y$ in row $i$. By (3.5), with $x$ and $y$ exchanged, $m_i(x)\le1-d(y)$. Here $m_i(x)>0$ and $d(y)>0$, so both sides lie in $(0,1)$. The function $\frac{\log(1-m)}m=-1-\frac m2-\frac{m^2}3-\cdots$ is strictly decreasing, so
\[
\log(1-m_i(x))\ \ge\ m_i(x)\,\frac{\log d(y)}{1-d(y)} .
\]
Take the weighted mean over the labels $y$ of $N(x)$ in row $i$, whose weight is $m_i(x)$, and sum over $i$. Then $\log\psi(x)$ is at least the weighted sum of $\frac{\log d(y)}{1-d(y)}$ over $y\in N(x)$. Now sum over $x$ and exchange the sums:
\[
\langle\log\psi\rangle\ \ge\ \langle c(d)\rangle,\qquad c(s)=\frac{s\log s}{1-s},\quad c(0)=0 .
\]
The function $c$ is continuous on $[0,1)$. It is strictly decreasing and strictly convex there, since on $(0,1)$
\[
c'(s)=\frac{\log s+1-s}{(1-s)^2}<0,\qquad c''(s)=\frac{\frac1s-s+2\log s}{(1-s)^3}>0 .
\]
The last numerator is $0$ at $s=1$ and has the derivative $-(1-\frac1s)^2$. By (3.6) the mean $\frac tn$ of $d$ is at most $\frac{n-1}n$. So Jensen's inequality, for $c$ and then for the exponential function, gives
\[
\tfrac1n\langle c(d)\rangle\ge c\bigl(\tfrac{n-1}n\bigr)=(n-1)\log\bigl(1-\tfrac1n\bigr),\qquad
\tfrac1n\langle\psi\rangle\ge\exp\bigl(\tfrac1n\langle\log\psi\rangle\bigr)\ge\bigl(1-\tfrac1n\bigr)^{n-1}.
\]

\emph{Equality.} Then $d=\frac{n-1}n$ for every label, and $m_i(x)=1-d(y)=\frac1n$ for every conflict $x\sim y$ with $y$ in row $i$. So every label has neighbours of weight $\frac1n$ in each other row, and by (3.5) $h=s=0$ for all conflicts. As in the proof of Theorem~3.5, Lemma~3.1 gives the classes. Conversely, for such classes $\psi=(1-\frac1n)^{n-1}$ for every label.\pmark

For $n=2$ there are other cases of equality, such as the cycle of eight labels in Section~2. For $2\le k\le n-2$ the question is open. The proof does not extend to $k=2$: for two labels $x,x'$ without a conflict, $N(x)\cup N(x')$ can contain a whole row, and then the logarithm is not finite.

\stitle{9}{What is open}

\lead{Question 9.1.} \emph{Is there an absolute constant $c'>0$ such that the union condition implies at least $(c'r)^n$ independent transversals?}

Conjecture~1.1 would give this with $c'=1/e$. Theorems~5.2 and~5.5 leave open only the case in which labels with nearly $r$ conflicts occur in many rows, and more than about $nr/\log n$ of them. If every row has at most $(1-c)r$ conflicts per label on average and every label has few in each single row, halving (Section~5.4) with \cite[Theorem~1.2]{GS} gives it. By Theorem~5.4 the difficulty lies in the last few rows.

\lead{Question 9.2.} \emph{Is Conjecture~1.1 true for $n=6$, where it claims $\frac5{324}r^6$? Is there an argument like that of Section~3 for all $n$ at once? Is \textup{(3.4)} true for $5\le k<n$?}

The step from $q_{k-1}$ to $q_k$ is the subject of Question~9.7.

\lead{Question 9.3.} \emph{For given $n$ and $r$, is the minimum always attained by a disjoint union of cliques?}

\lead{Question 9.4.} \emph{Let the rows have different sizes, and assume (6.1). Is there a random independent transversal that is uniform in every row?}

Theorem~6.1 settles equal sizes, Theorem~6.3 small rows with at most one conflict per label, and Theorem~6.2 gives half of the probabilities. Corollary~6.4 is open for $k\ge3$.

In general Step~3 of Theorem~6.1 fails: it uses that $p(N(x)\cup N(y))\le1$, and this can fail if $x$ and $y$ have conflicts in smaller rows. A random search and a partial search with a SAT solver, both for a few small rows, found no counterexample.

\lead{Question 9.5.} \emph{Let every row carry weights $q\ge0$ of sum $1$ with $q(N(x)\cup N(y))\le1$ for all $x,y$ in conflict. Is there a distribution $\mu$ on the independent transversals that chooses every label $v$ with probability $q(v)$ and has relative entropy $D(\mu\,\|\,q)\le\log(n^n/n!)$?}

The relative entropy is taken with respect to independent choices with the probabilities $q$. By Section~7 a positive answer would imply Conjecture~1.1, and the answer is yes for $n=2$, and for equal rows in the splitting form. Without the bound on the entropy, $\mu$ exists by Theorem~6.1. Otherwise we have only tests in floating point, for $n\le5$ and at most five labels in each row. They found no violation, but skipped graphs with slow convergence.

\lead{Question 9.6.} \emph{Let $0<D\le1$, let the rows have weight $1$, and let $m(N(x)\cup N(y))\le D$ for all $x,y$ in conflict. Is there no conflict with probability at least $\prod_{j=1}^{n-1}(1-jD/n)$?}

For $D=1$ this is Conjecture~1.1, and for $n=2$ the proof in Section~2 gives it. For disjoint cliques the answer is yes for every~$D$, by Theorem~2.2 (a label without conflicts may be divided into several labels of weight at most~$D$), and if $n/D$ is an integer, there is equality for $n/D$ cliques of equal weights. For other conflicts we have only tests: no violation in about $555{,}000$ random graphs with $n\le5$ and equal weights.

\lead{Question 9.7.} \emph{For which $k$ and $n$ does the union condition imply $q_k\ge\bigl(1-\frac{k-1}n\bigr)q_{k-1}$?}

It does for $k=2$, for $k=3$, and for $k=4$, $n\ge6$ (Theorem~3.6). The first open cases are $k=4$ and $n=4,5$. For $n=4$ the claim is $p\ge\frac14q_3$, a sharper form of the theorem on four rows. Some cases with large $k$ and $n$ are false, already for matrices~\cite{Wa}.

\lead{Question 9.8.} \emph{Is $\mathbf E\,Z\le Cn$ for the random costs of Section~5.6, with an absolute constant~$C$, whenever the union condition holds?}

This would answer Question~9.1. By Theorem~5.6 it is true with $C=2$ if the conflicts lie inside pieces of at most $r$ labels.

\lead{Question 9.9.} \emph{Let the union condition hold, and let every label have at most $sr$ conflicts, $\frac12\le s\le1$. What is the best lower bound for the number of independent transversals?}

For $s=\frac12$ the conjecture of Section~1.1 is $2(r/2)^n$, and for $s=1$ Conjecture~1.1 is $r^nn!/n^n$. We do not know how the base passes from $\frac12$ to~$\frac1e$. If rows have $(1+\delta)r$ labels and $|N(x)\cup N(y)|\le r$ for all conflicts, there is slack, and by Section~5.4 there are at least $(c(\delta)r)^n$ independent transversals. How does the best $c(\delta)$ behave for $\delta\to0$?

\stitle{10}{Earlier work}

\lead{Existence.} Haxell \cite{H01} proved that rows of $r\ge2d$ labels have an independent transversal if every label has at most $d$ conflicts. For the union condition see the end of Section~4. Haxell and Wdowinski \cite{HW} determine which pairs of bounds on the maximum degree and on the average degree in the rows are sufficient. For degree sums $|N(x)|+|N(y)|\le2(1-\varepsilon)r$ on conflicts, Zhang \cite{Zh} divides all labels into $r$ disjoint independent transversals,
if $r$ is large and every label has few conflicts in each single row.

\lead{Counting.} For at most $d$ conflicts at each label and rows of $2d$ labels, Cames van Batenburg, Haxell, Kang and Wdowinski \cite{CHKW} proved at least $(2d)^{n(1/2-1/(4d-2))}$, and \cite{AD} at least $(d/10)^n$, with a better constant than Theorem~5.2 gives in this case. Wanless and Wood \cite[Corollary~10]{WW} proved at least $(r/2)^n$ if the average number of conflicts in every row is at most $r/4$; for $c\ge\frac34$ this is better than Theorem~5.2. For at most $(1-c)r$ conflicts at each label, and few in each single row, \cite{LS} gives a bound $(c'r)^n$ by halving (Section~5.4).

\lead{Three rows.} If every label has conflicts of weight at most $\frac12$, the probability is at least $\frac14$ \cite[Proposition~1.5]{CHL}, with the case of equality in \cite[Theorem~19]{CHKW}.

We found no source for Conjecture~1.1 or for Theorems~1.2, 2.2, 3.5, 3.6, 5.2 and~6.1. For Theorem~3.6 the case of matrices is older, see Section~3.4. Theorem~6.1 extends~\cite{ABZ}.

\parttitle{A}{Checks by computer}

\lead{In Lean.} The \href{https://github.com/Sinity/independent-transversals}{repository} contains two projects for this paper, with Lean and Mathlib~4.37.1 \cite{ML}. In \href{https://github.com/Sinity/independent-transversals/tree/master/lean-three-rows}{\lean{lean-three-rows}} the theorems \lean{three_rows} and \lean{three_weighted_rows} are the two forms of the bound for $n=3$, for rows of $r$ labels and for weights. In \href{https://github.com/Sinity/independent-transversals/tree/master/lean-union}{\lean{lean-union}} the names for $n=4$ and $n=5$ are the same with \lean{four} and \lean{five}. There Lean's kernel multiplies out the certificates behind (3.2) and compares the coefficients.

The case of equality in Theorem~1.2 is \lean{three_rows_classes}, \lean{four_rows_classes} and \lean{five_rows_classes}, all in \lean{lean-union}, and with \lean{weighted_rows} in place of \lean{rows} for weights. In the form with weights, labels of weight $0$ are allowed. They are put into some class, but nothing is said about their conflicts. The theorems use Lemma~3.1, which is \lean{weighted_iff} for weights and \lean{count_iff} for rows of $r$ labels; both also contain its converse. The case of equality by the two properties in Lemma~3.1 has names that end in \lean{_equality}.

For $n=2$ the theorems are \lean{two_rows_count}, \lean{two_weighted_rows}, \lean{two_rows_count_equality} and \lean{two_weighted_rows_equality}. Theorem~3.5 is stated for the mean number of sets of three or four rows without a conflict, and its case of equality, like that of Theorem~8.2, by the two properties in Lemma~3.1. The other theorems with the tag ``Lean'' are in the same project, under the names printed with them; Corollary~6.4 is \lean{few_conflicts}, and \lean{equal_rows_entropy} is the entropy form for $n$ equal rows.

The Lean proofs follow the paper with these differences. In Theorem~2.1 the capacity step uses Theorem~7.1 for the graph without edges in place of \cite{MaL}. Gurvits's inequality was formalized by the authors of \href{https://github.com/cslib-community/cslib-frontier}{cslib-frontier}; the project contains shortened copies of two of their files. Van der Waerden's bound follows from it there and is used for Theorem~8.1. For Theorems~6.1 and~6.3 Lean has a direct proof of the search lemma. In Section~5 the bound of Lemma~5.1 is replaced by a slightly weaker one, which still gives the constants of the theorems. In Theorem~5.5 the exponent $+2$ in place of our $+1$ comes from rounding to whole numbers of labels. In Theorem~8.2 Lean uses tangents in place of Jensen's inequality. In Theorem~6.2(b) the two quoted theorems are replaced by their homological forms modulo~$2$, which are proved there.

For Theorem~7.3 Lean has a longer but self-contained and elementary proof. It uses neither zeros of polynomials nor Lorentzian polynomials. The log-concavity of $k!\,i_k$ for claw-free graphs, \lean{claw_free_log_concave}, comes from an exchange. In the graph on the symmetric difference of two independent sets every component is a path or a cycle, and exchanging the sets inside one component makes their sizes more equal. An inequality of Alexandrov--Fenchel type follows by induction, and then the rows are treated one at a time, as in Gurvits's proof. In Lean the $G_j$ need not be connected.

All these theorems use only the three standard axioms and are checked by Lean's own kernel. The README files of the two projects list which outside checkers have accepted which statements. In Lean the coefficients $c_i$ in Lemma~3.3 may have any sign.

The examples in Sections~1 and~2 with a Lean name are in the file \lean{CheckExamples.lean} of \lean{lean-union}, in the namespace \lean{UnionExamples}. For the classes with equality it states the count for rows of $ns$ labels, with $s$ labels of each of the $n$ classes in every row.

\lead{Not in Lean.} Theorems~2.2, 3.6 and~5.6 have written proofs. For $n=3$ Theorem~3.6 rests on a certificate with $62$ terms, \lean{hd3_certificate.json}, and the program \lean{hd3_check.py}. With exact fractions the program expands every term into the densities of patterns of five labels and compares the coefficients. It also computes the rank that is used in the case of equality, and tests every term on $22$ systems.

\lead{Exact programs.} Theorem~3.2, for all conflict graphs, is also checked by exact programs outside Lean. The certificates and programs are in \href{https://github.com/Sinity/independent-transversals/tree/master/computations/union}{\lean{computations/union}}. For each certificate one program compares all coefficients and checks all signs, in a few seconds. Another program checks the examples in Proposition~3.4 for $10\le n\le16$. The program \lean{route_example.py} proves the bound for the example after (2.1). It evaluates logarithms with $60$ digits, and the bound has a margin of more than $10^{-4}$ in the logarithm. Other programs tested the written proofs, some in floating point, or searched for counterexamples. All tests passed.

\references
\bibentry{ABZ}{R.~Aharoni, E.~Berger and R.~Ziv, \href{https://doi.org/10.1007/s00493-007-2086-y}{\emph{Independent systems of representatives in weighted graphs}}, Combinatorica \textbf{27} (2007), 253--267; \href{http://math.haifa.ac.il/berger/weightedisrs.ps}{authors' preprint}, whose numbering we use.}
\bibentry{AD}{Sinity, \emph{Counting independent transversals at twice the maximum degree}, 2026, \href{https://github.com/Sinity/independent-transversals}{paper and code}; \href{https://hexagonmath.org/2612.05701}{Hexagon 2612.05701}.}
\bibentry{Al}{D.~J.~Aldous, \href{https://doi.org/10.1002/rsa.1015}{\emph{The $\zeta(2)$ limit in the random assignment problem}}, Random Structures Algorithms \textbf{18} (2001), 381--418.}
\bibentry{BH}{P.~Br\"and\'en and J.~Huh, \emph{Lorentzian polynomials}, \href{https://arxiv.org/abs/1902.03719}{arXiv:1902.03719}, version 8, 2024, whose numbering we use.}
\bibentry{BKO}{P.~Buys, R.~J.~Kang and K.~Ozeki, \emph{Reconfiguration of independent transversals}, Random Structures Algorithms \textbf{67} (2025), e70025, \href{https://doi.org/10.1002/rsa.70025}{doi:10.1002/rsa.70025}; \href{https://arxiv.org/abs/2407.04367}{arXiv:2407.04367}.}
\bibentry{BSTT}{A.~Bondy, J.~Shen, S.~Thomass\'e and C.~Thomassen, \href{https://doi.org/10.1007/s00493-006-0009-y}{\emph{Density conditions for triangles in multipartite graphs}}, Combinatorica \textbf{26} (2006), 121--131.}
\bibentry{BW}{BeiningWu, notes 2903030, 2903033 and 2903175 on the \href{https://lefttosolve.com/p/independent-transversals-count-at-twice-maximum-degree}{Left to Solve problem page}, 2026.}
\bibentry{CHKW}{W.~Cames van Batenburg, P.~Haxell, R.~J.~Kang and R.~Wdowinski, \emph{Supersaturation and reconfiguration diameter of independent transversals}, \href{https://arxiv.org/abs/2611.21966}{arXiv:2611.21966}, 2026.}
\bibentry{CHL}{Y.~Chen, J.~He, A.~Lo, C.~Luo, J.~Ma and Y.~Zhao, \emph{Complete tripartite subgraphs of balanced tripartite graphs with large minimum degree}, \href{https://arxiv.org/abs/2411.19773}{arXiv:2411.19773}, version 3, 2026.}
\bibentry{DDSWY}{X.~Dai, W.~Deng, Y.~Shi, T.~Wu and Y.~Yang, \emph{A proof of the Dittert conjecture via boundary rigidity}, \href{https://arxiv.org/abs/2610.10545}{arXiv:2610.10545}, 2026.}
\bibentry{DFM}{M.~E.~Dyer, A.~M.~Frieze and C.~J.~H.~McDiarmid, \href{https://doi.org/10.1007/BF01589437}{\emph{On linear programs with random costs}}, Math.\ Programming \textbf{35} (1986), 3--16.}
\bibentry{Dj}{D.~\v Z.~{\DJ}okovi\'c, \emph{On a conjecture by van der Waerden}, Mat.\ Vesnik \textbf{4} (19) (1967), 272--276. Cited after \cite{Tr}.}
\bibentry{EM}{P.~J.~Eberlein and G.~S.~Mudholkar, \href{https://doi.org/10.1016/S0021-9800(68)80015-8}{\emph{Some remarks on the van der Waerden conjecture}}, J.\ Combin.\ Theory \textbf{5} (1968), 386--396. Cited after J.~Dubois, \href{https://www.cambridge.org/core/journals/canadian-journal-of-mathematics/article/note-on-the-van-der-waerden-permanent-conjecture/085073F15054FB624A4AA010C0F7DC18}{Canad.\ J.\ Math.\ \textbf{26} (1974), 352--354}.}
\bibentry{En}{A.~Engstr\"om, \href{https://web.archive.org/web/20170816162514/http://www.emis.de/journals/JIPAM/images/186_07_JIPAM/186_07.pdf}{\emph{Inequalities on well-distributed point sets on circles}}, J.\ Inequal.\ Pure Appl.\ Math.\ \textbf{8} (2007), no.~2, Art.~34.}
\bibentry{FG}{S.~Friedland and L.~Gurvits, \emph{Generalized Friedland--Tverberg inequality: applications and extensions}, \href{https://arxiv.org/abs/math/0603410}{arXiv:math/0603410}, version 2, 2006.}
\bibentry{GHH}{A.~Graf, D.~G.~Harris and P.~Haxell, \emph{Algorithms for weighted independent transversals and strong colouring}, \href{https://arxiv.org/abs/1907.00033}{arXiv:1907.00033}, version 8, 2021.}
\bibentry{GS}{S.~Glock and B.~Sudakov, \href{https://doi.org/10.1016/j.jctb.2022.01.004}{\emph{An average degree condition for independent transversals}}, J.\ Combin.\ Theory Ser.~B \textbf{154} (2022), 370--391; \href{https://arxiv.org/abs/2003.01683}{arXiv:2003.01683}.}
\bibentry{GuL}{L.~Gurvits, \emph{On multivariate Newton-like inequalities}, \href{https://arxiv.org/abs/0812.3687}{arXiv:0812.3687}, version 3, 2009.}
\bibentry{GuS}{L.~Gurvits, \href{https://doi.org/10.37236/790}{\emph{Van der Waerden/Schrijver--Valiant like conjectures and stable (aka hyperbolic) homogeneous polynomials: one theorem for all}}, Electron.\ J.\ Combin.\ \textbf{15} (2008), R66; \href{https://arxiv.org/abs/0711.3496}{arXiv:0711.3496}.}
\bibentry{H01}{P.~Haxell, \href{https://doi.org/10.1017/S0963548301004758}{\emph{A note on vertex list colouring}}, Combin.\ Probab.\ Comput. \textbf{10} (2001), 345--347.}
\bibentry{Ho}{W.~Hoeffding, \href{https://doi.org/10.1214/aoms/1177728178}{\emph{On the distribution of the number of successes in independent trials}}, Ann.\ Math.\ Statist.\ \textbf{27} (1956), 713--721.}
\bibentry{HW}{P.~Haxell and R.~Wdowinski, \emph{Degree criteria and stability for independent transversals}, \href{https://arxiv.org/abs/2305.10595}{arXiv:2305.10595}, 2023.}
\bibentry{Ki}{A.~D.~King, \emph{A stronger result on fractional strong colourings}, \href{https://arxiv.org/abs/1010.0032}{arXiv:1010.0032}, 2010; withdrawn.}
\bibentry{LaS}{M.~Laurent and A.~Schrijver, \href{https://homepages.cwi.nl/~lex/files/perma5.pdf}{\emph{On Leonid Gurvits's proof for permanents}}, Amer.\ Math.\ Monthly \textbf{117} (2010), 903--911; we use the numbering of the authors' preprint.}
\bibentry{LeS}{J.~Lee and J.~Seo, \emph{Lower bounds for multivariate independence polynomials and their generalisations}, \href{https://arxiv.org/abs/2602.02450}{arXiv:2602.02450}, version 2, 2026.}
\bibentry{LR}{J.~Leake and N.~Ryder, \emph{Generalizations of the matching polynomial to the multivariate independence polynomial}, \href{https://arxiv.org/abs/1610.00805}{arXiv:1610.00805}, version 4, 2019.}
\bibentry{LS}{P.-S.~Loh and B.~Sudakov, \href{https://doi.org/10.1016/j.jctb.2007.02.003}{\emph{Independent transversals in locally sparse graphs}}, J.\ Combin.\ Theory Ser.~B \textbf{97} (2007), 904--918; \href{https://arxiv.org/abs/0706.2124}{arXiv:0706.2124}.}
\bibentry{LXY}{J.~Li, B.~Xiong and Z.~Yang, \emph{A proof of the Dittert conjecture in dimension 4 via an exact constrained sum-of-squares certificate}, \href{https://arxiv.org/abs/2607.29191}{arXiv:2607.29191}, version 2, 2026.}
\bibentry{MaL}{M.~Marcus and L.~Lopes, \href{https://doi.org/10.4153/CJM-1957-037-9}{\emph{Inequalities for symmetric functions and Hermitian matrices}}, Canad.\ J.\ Math.\ \textbf{9} (1957), 305--312.}
\bibentry{ML}{The Lean community, \href{https://github.com/leanprover-community/mathlib4}{\emph{Mathlib}}; L.~de Moura and S.~Ullrich, \href{https://doi.org/10.1007/978-3-030-79876-5_37}{\emph{The Lean~4 theorem prover and programming language}}, CADE~28, 2021.}
\bibentry{Ra}{L.~Rabern, \emph{Coloring graphs with dense neighborhoods}, \href{https://arxiv.org/abs/1209.3646}{arXiv:1209.3646}, version 3, 2012.}
\bibentry{Raz}{A.~A.~Razborov, \href{https://doi.org/10.2178/jsl/1203350785}{\emph{Flag algebras}}, J.\ Symb.\ Log. \textbf{72} (2007), 1239--1282.}
\bibentry{Su1}{L.~Su, \emph{Sharp product bounds for correspondence edge colorings with prescribed marginals}, preprint, version 2, 2026, \href{https://doi.org/10.5281/zenodo.25398185}{doi:10.5281/zenodo.25398185}.}
\bibentry{Su2}{L.~Su, \emph{Two stars determine the optimal product bound for small weights}, preprint, 2026, \href{https://doi.org/10.5281/zenodo.25460062}{doi:10.5281/zenodo.25460062}.}
\bibentry{Tr}{L.~I.~Troanca, \emph{Permanents of doubly stochastic matrices}, M.Sc.\ thesis, University of Manitoba, 2008.}
\bibentry{TZ}{Y.~Tang and Y.~Zhao, \href{https://doi.org/10.1017/fms.2026.10314}{\emph{Number of independent transversals in multipartite graphs}}, Forum Math.\ Sigma \textbf{14} (2026), e157; \href{https://arxiv.org/abs/2504.03950}{arXiv:2504.03950}.}
\bibentry{Wa}{I.~M.~Wanless, \href{https://doi.org/10.1016/S0024-3795(98)10177-5}{\emph{The Holens--{\DJ}okovi\'c conjecture on permanents fails!}}, Linear Algebra Appl.\ \textbf{286} (1999), 273--285. Cited after \cite{Tr}.}
\bibentry{WW}{I.~M.~Wanless and D.~R.~Wood, \emph{A general framework for hypergraph colouring}, \href{https://arxiv.org/abs/2008.00775}{arXiv:2008.00775v3}.}
\bibentry{Zh}{X.~Zhang, \emph{An Ore-type degree condition for packing independent transversals}, \href{https://arxiv.org/abs/2612.00775}{arXiv:2612.00775}.}
\provenance{Sinity directed the project. Coordinated AI agents (Claude Opus~5.6, Anthropic) found the arguments, wrote the programs, the Lean proofs and this paper, and read each other's proofs. No human mathematical review has taken place. Code is released under Apache-2.0 and this paper under CC~BY~4.0.}
\vspace{6pt}
{\small\sffamily\color{muted}\textbf{MSC 2020:} 05C69; 05C35, 05C30, 05D15, 15A15, 68V20.\quad
\textbf{Keywords:} independent transversal, permanent.\par}
\end{document}